\documentclass[a4paper,USenglish]{lipics-v2021}
\hideLIPIcs
\usepackage{mathtools,microtype,tikz}
\usepackage{algorithm,algpseudocode,needspace,placeins}
\usetikzlibrary{arrows.meta,calc,positioning}
\theoremstyle{definition}
\newtheorem{defn}[theorem]{Definition}
\newcommand{\VCA}{\textnormal{\textsc{Vertex Connectivity Augmentation}}}
\newcommand{\YES}{\textnormal{\texttt{YES}}}
\newcommand{\NO}{\textnormal{\texttt{NO}}}

\newcommand{\stephead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\defproblemx}[6]{%
  \par\medskip\noindent
  \begingroup
  \setlength{\fboxsep}{5pt}%
  \renewcommand{\arraystretch}{1.14}%
  \fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
    \begin{tabularx}{\linewidth}{@{}>{\bfseries}l@{\hspace{1.15em}}>{\raggedright\arraybackslash}X@{}}
      \multicolumn{2}{@{}l@{}}{\makebox[\linewidth][l]{\textsc{#1}\hfill#3}}\\[2pt]
      #5 & #2\\
      #6 & #4
    \end{tabularx}
  \end{minipage}}%
  \endgroup\par\medskip}

\newcommand{\defmyproblem}[4]{\defproblemx{#1}{#2}{\textbf{Parameter}~#3}{#4}{Input}{Task}}

\definecolor{navyink}{HTML}{243F55}
\definecolor{arcblue}{HTML}{175982}
\definecolor{layerfill}{HTML}{EDF4FA}
\definecolor{linkred}{HTML}{9F3527}

\tikzset{
  cell/.style={rounded corners=2pt,draw=arcblue,fill=layerfill,
               minimum width=1.8cm,minimum height=0.65cm,inner sep=2.7pt,font=\small},
  tagtext/.style={font=\small,fill=white,inner sep=1.2pt},
  pointto/.style={line width=.7pt,draw=navyink,-{Stealth[length=5pt]}},
  port/.style={circle,draw=navyink,fill=white,inner sep=1.3pt,
               minimum size=18pt,font=\small},
  ordinary/.style={line width=.85pt,draw=arcblue},
  special/.style={line width=.95pt,draw=linkred,dash pattern=on 4pt off 2pt},
  direct/.style={ordinary,-{Stealth[length=5pt]}},
  linkarc/.style={special,-{Stealth[length=5pt]}},
  annot/.style={font=\small,fill=white,inner sep=1.1pt}
}

\newcommand{\Lset}{\mathcal L}
\newcommand{\Oset}{\mathcal O}
\newcommand{\Fset}{\mathcal F}
\newcommand{\forest}{\mathcal T}
\newcommand{\ports}{\Omega}
\newcommand{\allout}{\Omega^+}
\newcommand{\allin}{\Omega^-}
\newcommand{\op}[1]{\overline{#1}}
\newcommand{\rev}[1]{\overleftarrow{#1}}
\newcommand{\linkof}{\operatorname{link}}
\newcommand{\parn}{\operatorname{par}}
\newcommand{\lev}{\operatorname{dep}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\solve}{\textnormal{\textsc{Solve}}}
\newcommand{\marklink}{\textnormal{\textsc{Mark}}}
\newcommand{\headtest}{\textnormal{\textsc{TestHead}}}
\newcommand{\fail}{\bot}
\newcommand{\tags}{\operatorname{tags}}
\newcommand{\neigh}{\operatorname{N}}
\newcommand{\sng}[1]{\mathbf{s}_{#1}}
\newcommand{\two}[2]{\mathbf{p}_{#1,#2}}

\title{Vertex Connectivity Augmentation Parameterized by the Number of Links is FPT}
\titlerunning{Vertex Connectivity Augmentation Parameterized by the Number of Links}
\author{Shivesh K. Roy}
  {Chennai Mathematical Institute, India \and \url{https://sites.google.com/view/shiveshroy}}
  {roykumarshivesh@gmail.com}{https://orcid.org/0000-0003-0896-3437}{}
\authorrunning{S. K. Roy}
\Copyright{Shivesh K. Roy}
\AtBeginDocument{\hypersetup{pdfauthor={Shivesh K. Roy},pdfsubject={Parameterized graph algorithms},
  pdftitle={Vertex Connectivity Augmentation Parameterized by the Number of Links is FPT},
  bookmarksopen=false,bookmarksdepth=2}}

\begin{document}
\nolinenumbers
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\maketitle
\makeatletter\let\@oddfoot\@empty\makeatother

\begin{abstract}
In \textsc{Vertex Connectivity Augmentation}, we are given an
undirected graph $G$ on $n$ vertices, a set $L$ of nonedges of $G$,
called links, and two nonnegative integers $k$ and $\lambda$.
The task is to decide whether we can add at most $k$ links from
$L$ to make $G$ $\lambda$-vertex-connected. Korhonen and Thorup
[FOCS,~2026] gave an algorithm with running time
$2^{O(k\log(k+\lambda))}n^{O(1)}$ for this problem and asked
whether the problem is fixed-parameter tractable when
parameterized by $k$ alone.

We answer this question affirmatively by giving a deterministic 
algorithm with running time $2^{O(k\log k)}n^{O(1)}$. 
The main ingredient of our algorithm is a procedure that marks
$O(k^{12})$ links. Whenever we need to add at least one link and
the remaining budget suffices, one of the marked links belongs to a
minimum solution. We use minimum cuts to locate the two endpoints
of such a link. To bound the number of distinct links marked over
all the choices made by the procedure, we give a counting argument
using alternating paths and the parity of the number of perfect
matchings with a prescribed multiset of edge labels.
\end{abstract}

\section{Introduction}\label{sec:intro}

How many edges do we need to add to a graph $G$ so that it remains
connected after deleting any one vertex? Consider a path on at
least four vertices. Adding the edge joining its endpoints gives
us a cycle and hence one edge suffices. Suppose now that we can add
an edge only between two vertices at distance two on the path.
For each internal vertex $v$, the only such edge that joins the two
components of $G-v$ is the edge between the two neighbors of $v$.
Thus, we need to add all these edges. Conversely, on adding them,
the deletion of any internal vertex leaves the graph connected.
The same holds for the deletion of either endpoint. Hence, for an
$n$-vertex path, we now need $n-2$ edges.

In this paper, we study the generalization of this problem where
the set of edges that we can add and the desired vertex connectivity
are both part of the input. Let $G$ be a simple undirected graph.
Following Korhonen and Thorup~\cite{kt}, we say that $G$ is
\emph{$\lambda$-vertex-connected} if there is no set of fewer than
$\lambda$ vertices whose deletion leaves more than one connected
component. We call each member of a given set
$L\subseteq\binom{V(G)}{2}\setminus E(G)$ a \emph{link}.
For $S\subseteq L$, we denote by $G+S$ the graph obtained from $G$
by adding all the links in $S$. We study the following problem.

\defmyproblem{Vertex Connectivity Augmentation}
  {A graph $G$, a set $L\subseteq\binom{V(G)}{2}\setminus E(G)$ of
   links and two nonnegative integers $k$ and $\lambda$.}
  {$k$}
  {Decide whether there exists a set $S\subseteq L$ of size at most
   $k$ such that $G+S$ is $\lambda$-vertex-connected.}

The problem is NP-hard even for $\lambda=2$. Indeed, given an
instance $H$ of \textsc{Hamiltonian Cycle}~\cite{karp} on $n\geq 3$
vertices, let $G$ be the edgeless graph on $V(H)$, let $L=E(H)$ and
set $k=n$. A Hamiltonian cycle of $H$ gives a solution. Conversely,
every vertex of a $2$-vertex-connected graph on at least three
vertices has degree at least two. Since we can add at most $n$ edges,
every vertex of a solution graph has degree exactly two. The graph
is connected and hence it is a Hamiltonian cycle of $H$.

\subsection{Related work and our result}\label{sec:related}

\stephead{When every missing edge is available.}
Eswaran and Tarjan~\cite{et} and Plesn\'ik~\cite{plesnik}
studied the minimum number of edges needed to make a graph
$2$-vertex-connected. Hsu and Ramachandran~\cite{hr} gave a
linear-time algorithm for this problem, correcting an earlier
algorithm of Rosenthal and Goldner~\cite{rg}.

For an arbitrary target $\lambda$, Jackson and Jord\'an~\cite{jj}
showed that finding a minimum set of edges to add is
fixed-parameter tractable (FPT) parameterized by $\lambda$.
V\'egh~\cite{vegh} gave a polynomial-time algorithm for increasing
the vertex connectivity from $\lambda-1$ to $\lambda$, even when
$\lambda$ is part of the input.

\stephead{When the set of links is part of the input.}
For $\lambda=2$ and a connected input graph, Guo and
Uhlmann~\cite{gu} gave a kernel with $O(k^2)$ vertices and links
for \VCA. Under the same assumptions, Marx and V\'egh~\cite{mv}
showed that finding a minimum-cost solution with at most $k$
links is FPT parameterized by $k$. Nutov~\cite{nutov} showed that
\VCA\ is FPT parameterized by $k$ when $\lambda=3$ and the input
graph is $2$-vertex-connected.

Carmesin and Ramanujan~\cite{cr} gave a $2^{O(k\log k)}n^{O(1)}$-time
algorithm for every $\lambda\leq 4$, without any assumption on
the initial connectivity of the graph. For $\lambda=2$, Koana and
Kumabe~\cite{kk} gave a deterministic algorithm with running time
$36^k n^{O(1)}$, also allowing the input graph to be disconnected.

One can also assign a cost to each link and ask for a solution
of minimum total cost without bounding the number of links.
For $\lambda=2$, Frederickson and Ja'Ja'~\cite{frederickson}
showed that this problem is NP-hard even for connected input
graphs and gave a constant-factor approximation algorithm.
For increasing the vertex connectivity from $\lambda-1$ to
$\lambda$, Belgi and Nutov~\cite{bn} gave a $17/3$-approximation
algorithm for undirected graphs.

\stephead{Edge connectivity augmentation.}
Here we require the graph to remain connected after the deletion
of fewer than $\lambda$ edges. For $\lambda=2$ and a connected
input graph, Guo and Uhlmann~\cite{gu} observed that a result of
Nagamochi~\cite{nag} on \textsc{Tree Augmentation} implies that
the problem is FPT parameterized by $k$. Marx and V\'egh~\cite{mv}
removed the assumption that the input graph is connected for
$\lambda=2$. For arbitrary $\lambda$, they also gave an FPT
algorithm for increasing the edge connectivity from $\lambda-1$
to $\lambda$ using at most $k$ links of minimum total cost.
For this last problem, Basavaraju et al.~\cite{basavaraju}
obtained a running time of $9^k$ times a polynomial in the input
size.

\stephead{Directed vertex connectivity augmentation.}
When every missing arc is available, Frank and Jord\'an~\cite{fj}
gave a polynomial-time algorithm for finding a minimum set of arcs
whose addition makes a digraph $\lambda$-vertex-connected.
V\'egh and Bencz\'ur~\cite{vb} gave a combinatorial algorithm
for this problem. When the set of available arcs is part of the
input, the construction of Lando and Nutov~\cite{ln} relates
the directed problem to \VCA. As explained in~\cite{roy}, for
a digraph on $n$ vertices and $1\leq\lambda\leq n-1$, the
construction preserves the budget $k$ and changes the target
connectivity from $\lambda$ to $n+\lambda$.

\Needspace{11\baselineskip}
\stephead{Our result.}
For arbitrary initial and target connectivities, Korhonen and
Thorup~\cite{kt} gave algorithms for \textsc{Edge Connectivity
Augmentation} and \VCA\ with running times $2^{O(k\log k)}n^{O(1)}$
and $2^{O(k\log(k+\lambda))}n^{O(1)}$, respectively.
Thus, the edge connectivity problem is FPT parameterized by $k$
alone. They asked whether the same holds for \VCA.
We answer their question in the affirmative. Throughout the paper,
$n$ denotes the number of vertices of the input graph.

\begin{theorem}\label{thm:main}
There is a deterministic combinatorial algorithm for \VCA\ with
running time $2^{O(k\log k)}n^{O(1)}$. On a \YES-instance, the
algorithm also returns a set of at most $k$ links whose addition
makes the graph $\lambda$-vertex-connected.
\end{theorem}

Theorem~\ref{thm:main} holds for an arbitrary set of links and
for every initial vertex connectivity. In particular, we do not
require the input graph to be $(\lambda-1)$-vertex-connected.

\subsection{Why can there be many choices for a link?}\label{sec:choices}

The number of links that belong to some minimum solution can be
arbitrarily large even when $k=2$. Consider two disjoint cliques
on $\{a_0,\ldots,a_q\}$ and $\{b_0,\ldots,b_q\}$, where $q\geq 2$.
Let $a_i b_i$, $i\in\{1,\ldots,q\}$, be the only edges between the
two cliques. Let $L=\{a_0b_i,a_i b_0\mid 1\leq i\leq q\}$ and
$\lambda=q+1$. Figure~\ref{fig:cliques} illustrates the example
for $q=3$.

Since $a_0$ and $b_0$ have degree $q$, we have to add a link
incident with each of them. Suppose we add $a_0b_i$ and $a_i b_0$.
Then there is a matching of size $q+1$ between the two cliques.
Deleting at most $q$ vertices leaves at least one edge of this
matching. The remaining vertices in each clique induce a connected
graph. Thus, the two links form a solution.

Suppose instead that we add $a_0b_i$ and $a_j b_0$, where $i\ne j$.
Delete $b_i$, $a_j$ and $a_\ell$ for every
$\ell\in\{1,\ldots,q\}\setminus\{i,j\}$. We have deleted $q$
vertices and no edge joins the two remaining nonempty cliques.
Thus, these two links do not form a solution. Consequently, every
link in $L$ belongs to a minimum solution, but the choice of one
link determines the other.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \pos/\j in {0/1,6.6/2}{
 \begin{scope}[shift={(\pos,0)}]
   \foreach \x in {0,3.6}{
     \draw[draw=arcblue!58,fill=layerfill,rounded corners=8pt]
       (\x-.58,.49) rectangle (\x+.58,-3.18);
   }
   \foreach \i in {0,...,3}{
     \node[port] (a\i) at (0,-.9*\i) {$a_{\i}$};
     \node[port] (b\i) at (3.6,-.9*\i) {$b_{\i}$};
   }
   \foreach \i in {1,2,3}{\draw[ordinary] (a\i)--(b\i);}
   \draw[special] (a0)--(b1) (a\j)--(b0);
   \ifnum\j=1
     \node at (1.8,-3.62) {(a) A solution};
   \else
     \foreach \u in {b1,a2,a3}
       \draw[linkred,line width=.95pt] (\u.south west)--(\u.north east);
     \node at (1.8,-3.62) {(b) A separator of size three};
   \fi
 \end{scope}
}
\end{tikzpicture}
\caption{Each shaded set induces a clique. Solid edges between the
cliques belong to $G$ and dashed edges are the two chosen links.
In (a), the two links together with $a_2b_2$ and $a_3b_3$ form a
perfect matching. In (b), deleting the three vertices marked with a
slash separates $a_0$ from $b_0$.}
\label{fig:cliques}
\end{figure}

\subsection{Our approach}\label{sec:overview}

As in the algorithms of Carmesin and Ramanujan~\cite{cr} and
Korhonen and Thorup~\cite{kt}, it suffices to find a small set
of links which contains a link of \emph{some} minimum solution.
In the example above, even a single link would suffice for this
purpose. In general, we show how to compute a set of $O(k^{12})$
links on which we can branch. The exponent of $k$ in this bound
is independent of $\lambda$.

\stephead{Locating one endpoint.}
We use iterative compression~\cite{rsv}. This allows us to assume
that we have a set of at most $k+1$ links whose addition makes the
graph $\lambda$-vertex-connected. We use the endpoints of these
links as terminals. To deal with a vertex that belongs to a
separator, we split each vertex into an input and an output.
For every cut of value less than $\lambda$ that witnesses a
failure of connectivity, there is a terminal output on one side
and a terminal input on the other side.

Consider a minimum solution. If we remove a link of the solution,
the connectivity requirement fails. In the split graph, this gives
us a cut of value $\lambda-1$. We choose a solution, a link and a
direction of the link so that a corresponding side $U$ of the cut
has minimum cardinality. We show that even in the graph before
adding the solution, removing any nonempty set of nonterminal
ports from $U$ strictly increases its cut value. This allows us to
locate the tail of the chosen link by guessing only the terminal
ports in $U$ and computing a minimum cut.

\stephead{Locating the other endpoint.}
Several links can pass the test for the tail. We order the links
in each direction and use the heads of the earlier choices to
restrict the search. When we remove our chosen link, we can
sometimes remove another link, or add a different one, and still
maintain connectivity $\lambda-1$. We use all the sets of links
obtained in this way in the proof of correctness. The algorithm
does not compute these sets.

To carry out the test, we construct a rooted forest. Each node of
the forest contains a copy of the split graph. A link that we
can still buy gives rise to arcs going from a child to its parent.
We use minimum cuts on paths of this forest to decide which
terminal outputs must be placed together. A minimum cut on the
whole forest then gives us a set of possible heads. If the test
fails for a link, a small set of earlier choices suffices to
explain the failure. We use these choices to restrict the search
for the tail further.

\stephead{Bounding the number of links.}
The tests for the two endpoints and the use of alternating
paths to combine them are related to the approach for directed
connectivity augmentation in~\cite{roy}. In the present problem
the two arcs representing an undirected link have to be added or
removed together. Moreover, a cut can have value close to
$\lambda$ even when only a few links remain to be added.

Let $m$ be the remaining budget and let
$\beta=\max\{0,\lambda-m\}$. We can reject an instance if a cut
witnessing a failure of connectivity has value less than $\beta$.
For the tail we use a flow of value $\beta$ to account for this
part of the cut. For the head, a path consisting of $d$ nodes in
the forest can have cut value as large as $\beta d+k^{O(1)}$.
We account for the first $\beta d$ units using $\beta$ paths
in each of the $d$ copies of the split graph. The terminal to
which we route these paths can be different in different parts
of the forest.

Our main counting argument shows how to use these different
choices of terminals in a single bipartite graph. We assign
labels, called tags, to its edges. We count perfect matchings
with the same multiset of tags modulo two. In particular, this
allows us to move an assignment from one copy of the graph to
another. We then bound the number of marked links over all the
guesses of the terminals and all the forests constructed by the
algorithm. The algorithm itself only uses cuts and search.

\stephead{Organization of the paper.}
In Section~\ref{sec:pre} we give the cut formulation and describe
the compression step. Sections~\ref{sec:algorithm}
and~\ref{sec:test} describe the algorithm. In
Sections~\ref{sec:chosen}--\ref{sec:strict} we prove that the
algorithm marks a link of a minimum solution whenever one is
needed and the budget suffices. In
Sections~\ref{sec:matching}--\ref{sec:transfer} we bound the
number of marked links. We complete the proof of
Theorem~\ref{thm:main} in Section~\ref{sec:finish}.

\section{Preliminaries and iterative compression}\label{sec:pre}

In this section we express the vertex connectivity requirement in
terms of directed cuts. We then show how to obtain the small set
of terminals used in the algorithm.

For a nonnegative integer $r$, let $[r]=\{1,\ldots,r\}$, where
$[0]=\emptyset$. We write $X+x$ and $X-x$ for $X\cup\{x\}$ and
$X\setminus\{x\}$, respectively, when the meaning is clear.
For a statement $Q$, let $\ind[Q]$ be one if $Q$ is true and zero
otherwise. In a digraph, we distinguish parallel arcs. Whenever
convenient, we replace an arc of integral capacity $c$ by $c$
distinct arcs of capacity one.

We may assume that $k\leq |L|$, since we can replace $k$ by
$\min\{k,|L|\}$. If $\lambda=0$ or $n\leq 1$, we return the
empty set. Under the deletion definition, a complete graph is
$\lambda$-vertex-connected for every $\lambda$. If $\lambda\geq
n-1$, any two nonadjacent vertices can be separated by deleting
the other $n-2$ vertices. Hence in this case it is necessary and
sufficient that all the missing edges belong to $L$ and their
number be at most $k$. We can test this in polynomial time.
With the convention that a $\lambda$-vertex-connected graph must
have at least $\lambda+1$ vertices, one first rejects if
$\lambda>n-1$. In the rest of the paper, we assume that
$1\leq\lambda\leq n-2$.

\subsection{Directed cuts and flows}\label{sec:cuts}

Let $D$ be a digraph with nonnegative integral capacities. For
disjoint sets $X,Y\subseteq V(D)$, let $d_D(X,Y)$ denote the
total capacity of the arcs from $X$ to $Y$. Let
$d_D(X)=d_D(X,V(D)\setminus X)$. We say that an arc \emph{leaves}
$X$ if its tail is in $X$ and its head is outside $X$. For
$X,Y\subseteq V(D)$, counting the contribution of each arc gives
\begin{align}
 d_D(X)+d_D(Y)
 &=d_D(X\cap Y)+d_D(X\cup Y) \notag\\
 &\quad +d_D(X\setminus Y,Y\setminus X)
      +d_D(Y\setminus X,X\setminus Y).\label{eq:uncross}
\end{align}
In particular, the function $d_D$ is submodular. We will also
use the last two terms of~\eqref{eq:uncross} in the proof of
Lemma~\ref{lem:blocked}.

For disjoint sets $P,Z\subseteq V(D)$, consider the problem of
minimizing $d_D(X)$ over the sets $X$ that contain $P$ and are
disjoint from $Z$. We say that the vertices in $P$ are \emph{pinned}
and those in $Z$ are \emph{excluded}. By~\eqref{eq:uncross},
both the intersection and the union of two minimizers are
minimizers. In particular, there is a unique minimizer contained
in every minimizer. We call it the \emph{least minimizer}.
It is the only inclusion-minimal minimizer.

We recall how to find the least minimizer using the residual
digraph of a maximum flow. For a description of all minimum cuts
using this digraph, see Picard and Queyranne~\cite{pq}.
Add a source with an arc to
each vertex of $P$ and a sink with an arc from each vertex of $Z$.
Give each of these arcs capacity greater than the sum of the
capacities of $D$. Compute a maximum flow. The set reached from
the source in the residual digraph, restricted to $V(D)$, is the
least minimizer. Indeed, no residual arc leaves the source side
of a minimum cut, and the reachable set itself gives a minimum
cut. We use the max-flow min-cut theorem and integrality of flows
with integral capacities~\cite{ff}. When we require a specified
number of arc-disjoint paths in a unit-capacity digraph, we use
an integral flow and remove cycles from it.

We also use a flow whose value may be smaller than the maximum
flow value. If $K$ is the residual digraph of a flow of value $b$
from $s$ to $t$ in $D$, then for every $X$ containing $s$ and
omitting $t$ we have
\begin{equation}\label{eq:residual}
 d_K(X)=d_D(X)-\text{flow leaving }X+\text{flow entering }X
       =d_D(X)-b.
\end{equation}
The last equality follows from flow conservation at every vertex
in $X$ other than $s$.

\subsection{The split graph}\label{sec:split}

We use a variant of the vertex-splitting construction of Even
and Tarjan~\cite{even}. The vertex set of the split graph remains
the same throughout the algorithm.
For each $v\in V(G)$, we have an \emph{input}
$v^-$ and an \emph{output} $v^+$. We call these two vertices
the \emph{ports} of $v$. Let $\allin$ and $\allout$ be the sets
of all inputs and all outputs, respectively, and let
$\ports=\allin\cup\allout$.

For a graph $H$ on $V(G)$, let $D(H)$ be the digraph on $\ports$
constructed as follows.
\begin{enumerate}
\item For every $v\in V(G)$, add the arc $v^-v^+$ of capacity
one and the arc $v^+v^-$ of capacity $\lambda+1$. We call the
first arc the \emph{gate} of $v$.
\item For every $uv\in E(H)$, add the two arcs $u^+v^-$ and
$v^+u^-$, each of capacity one. We call these \emph{edge arcs}.
\end{enumerate}
When $D=D(H)$ and $F$ is a set of nonedges of $H$, we write
$D+F$ for $D(H+F)$. In particular, adding a link to $D$ means
adding both its edge arcs. We use the same convention for deleting
links. When we need to delete individual arcs, we say so explicitly.

\begin{defn}[Admissible sets and shores]\label{def:shore}
A set $X\subseteq\ports$ is \emph{admissible} if it contains
an output and omits an input. We call $X$ \emph{normalized} if
$v^+\in X$ implies $v^-\in X$ for every $v\in V(G)$.
An admissible set $X$ with $d_D(X)=q$ is a \emph{$q$-shore}
of $D$. We say that $D$ is \emph{$q$-feasible} if
$d_D(X)\geq q$ for every admissible set $X$.
\end{defn}

If $d_D(X)\leq\lambda$, then $X$ is normalized, since otherwise
some arc of capacity $\lambda+1$ leaves $X$. For a normalized
set $X$, at most one of the two arcs of a link can leave $X$.
Indeed, if $u^+v^-$ leaves $X$, then $u^-\in X$ and
$v^+\notin X$. Thus, adding one link increases the value of such
a cut by at most one.

\begin{lemma}\label{lem:split}
A graph $H$ on $V(G)$ is $\lambda$-vertex-connected if and only
if $D(H)$ is $\lambda$-feasible.
\end{lemma}
\begin{proof}
Let $D=D(H)$. Suppose that there is a set $S$ of fewer than
$\lambda$ vertices such that $H-S$ has at least two components.
Let $A$ be the vertex set of one of these components. Take
both ports of every vertex in $A$ and just the input of every
vertex in $S$. The resulting set is admissible. The only arcs
leaving it are the gates of the vertices of $S$. Thus $D$ is
not $\lambda$-feasible.

For the converse, let $X$ be an admissible set of value less than
$\lambda$ in $D$. Since $X$ is normalized, we can partition
$V(G)$ into the three sets
\[
 A=\{v\mid v^+\in X\},\qquad
 S=\{v\mid v^-\in X,\ v^+\notin X\},\qquad
 C=\{v\mid v^-\notin X\}.
\]
Both $A$ and $C$ are nonempty. The arcs leaving $X$ are precisely
the gates of the vertices of $S$ and one arc for every edge of
$H$ between $A$ and $C$. Let $e_H(A,C)$ be the number of these
edges. If every vertex of $A$ were adjacent to every vertex of
$C$, we would have
\[
 d_D(X)=|S|+|A||C|\geq |S|+|A|+|C|-1=n-1,
\]
a contradiction. Choose nonadjacent vertices $a\in A$ and $c\in C$.
For each edge between $A$ and $C$, choose one endpoint different
from both $a$ and $c$. We can do so since $ac\notin E(H)$.
Let $S'$ consist of $S$ and all the chosen endpoints. Then
$|S'|\leq |S|+e_H(A,C)=d_D(X)<\lambda$. In $H-S'$, both $a$
and $c$ are present, and there is no edge between the remaining
vertices of $A$ and $C$. Thus $H-S'$ is disconnected.
\end{proof}

For any $q\leq\lambda$ we can test $q$-feasibility by computing
a minimum cut from $u^+$ to $v^-$ for every pair of distinct
vertices $u,v$. Indeed, an admissible set of value less than
$q$ is normalized and hence any output in it and any input
outside it belong to distinct vertices. Conversely, every source
side of such a cut is admissible.

\stephead{The two directions of an undirected link.}
For a port $x$, let $\op{x}$ be the other port of the same
vertex. For $X\subseteq\ports$, let
$X^*=\{x\in\ports\mid \op{x}\notin X\}$. We call $X^*$ the
\emph{mate} of $X$. Thus, for a normalized set, the vertices with
both ports inside exchange roles with the vertices with both ports
outside. A vertex with only its input inside still has just its
input inside. See Figure~\ref{fig:mate}. The mate of an arc $xy$ is $\op y\,\op x$.
An arc leaves $X$ if and only if its mate leaves $X^*$.
The two arcs of a link are mates of each other. Each gate and
each arc of capacity $\lambda+1$ is its own mate.

In particular, in any split graph $D$ we have $d_D(X)=d_D(X^*)$.
Also, $X$ is admissible if and only if $X^*$ is admissible.
The operation reverses inclusion, $(X^*)^*=X$ and
$(X\cup Y)^*=X^*\cap Y^*$. Both $X$ and $X^*$ are normalized
whenever $X$ is normalized.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \dx/\side/\idx in {0/X/1,6.65/{X^*}/2}{
 \begin{scope}[shift={(\dx,0)}]
  \ifnum\idx=1
    \filldraw[rounded corners=6pt,draw=arcblue!55,fill=layerfill]
      (-.58,.59)--(2.7,.59)--(2.7,-.61)--(1.05,-.61)
      --(1.05,-2.41)--(-.58,-2.41)--cycle;
  \else
    \filldraw[rounded corners=6pt,draw=arcblue!55,fill=layerfill]
      (1.65,.59)--(4.95,.59)--(4.95,-2.41)--(3.32,-2.41)
      --(3.32,-.61)--(1.65,-.61)--cycle;
  \fi
  \foreach \x/\v in {0/u,2.18/w,4.36/v}{
     \node[port] (\v i) at (\x,0) {$\v^-$};
     \node[port] (\v o) at (\x,-1.8) {$\v^+$};
     \draw[direct] (\v i) -- (\v o);
  }
  \draw[linkarc] (uo) to[bend right=11] (vi);
  \draw[linkarc] (vo) to[bend right=11] (ui);
  \node at (2.18,-2.83) {$\side$};
 \end{scope}
}
\end{tikzpicture}
\caption{The shaded regions represent $X$ and $X^*$. The input of
$w$ belongs to both. The dashed arc $u^+v^-$ leaves $X$ and its
mate $v^+u^-$ leaves $X^*$. Only the gates and the two arcs of the
link $uv$ are shown.}
\label{fig:mate}
\end{figure}

\subsection{The compression step}\label{sec:compression}

We use iterative compression in the following form. Order the
links as $e_1,\ldots,e_\ell$. For $0\leq i\leq\ell$, let
$L_i=\{e_1,\ldots,e_i\}$ and $G_i=G+(L\setminus L_i)$.
At step $i$, our task is to find a set $S_i\subseteq L_i$ of
size at most $k$ such that $G_i+S_i$ is $\lambda$-vertex-connected,
or to conclude that no such set exists.

We first check whether $G_0=G+L$ is $\lambda$-vertex-connected.
If it is not, the instance is a \NO-instance. Otherwise, set
$S_0=\emptyset$. Suppose we have obtained $S_{i-1}$. As
$G_i+(S_{i-1}\cup\{e_i\})=G_{i-1}+S_{i-1}$, the set
$R=S_{i-1}\cup\{e_i\}$ has size at most $k+1$ and is a feasible
augmentation of $G_i$. We call $R$ the \emph{reference set} for
this step. We must find an augmentation using at most $k$ links
from $L_i$. This augmentation may contain links of $R$.

To justify this procedure, suppose that $S$ is a solution of the
original instance. For every $i$, the graph $G_i+(S\cap L_i)$
contains $G+S$. Therefore every compression step has a solution.
Conversely, a solution at the last step is a solution of the
original instance, since $G_\ell=G$ and $L_\ell=L$. Thus, if any
compression step fails we can answer \NO.

\subsection{The instance at a node of the search tree}\label{sec:node}

Fix a compression step. Let $T$ consist of both ports of every
endpoint of a link of $R$. We call the members of $T$
\emph{terminal ports}, and put $T^+=T\cap\allout$,
$T^-=T\cap\allin$ and $\tau=|T|$. We have $\tau\leq 4(k+1)$.
The set $T$ stays unchanged throughout this step.

At a node of the search tree, $B$ is the split graph with the
links already chosen at this step added to it, $\Lset$ is the
set of links that we may still add and $m$ is the remaining
budget. Initially, $B=D(G_i)$, $\Lset=L_i$ and $m=k$. A
\emph{completion} is a set $S\subseteq\Lset$ such that $B+S$
is $\lambda$-feasible. A minimum completion is one of minimum
cardinality. If a link of $R$ has already been chosen, it is
present in $B$. Adding the remaining links of $R$ to $B$ therefore
gives a $\lambda$-feasible graph.

\begin{observation}\label{obs:terminals}
If $X$ is admissible and $d_B(X)<\lambda$, then $X$ contains
a member of $T^+$ and omits a member of $T^-$. The same conclusion
holds if $d_{B+F}(X)<\lambda$ for any $F\subseteq\Lset$.
\end{observation}
\begin{proof}
Some arc of a reference link that is still absent from $B$ must
leave $X$. Both its endpoints are in $T$. For the second assertion,
use $d_B(X)\leq d_{B+F}(X)$.
\end{proof}

At \emph{every} node we first test whether $B$ is
$\lambda$-feasible. If it is, we return the empty completion.
Otherwise, if $m=0$, we return failure. Put
$h=\lambda-1$ and $\beta=\max\{0,\lambda-m\}$. If $B$ is not
$\beta$-feasible, we return failure. Indeed, an admissible set
of value less than $\beta$ is normalized and each new link
increases its value by at most one. Even $m$ new links cannot
increase its value to $\lambda$. We recompute $\beta$ whenever
the budget changes.

We call a node that passes these tests and still needs a link
an \emph{active node}. At such a node, $1\leq m\leq k$ and
$0\leq h-\beta\leq m-1$. The latter inequality will allow us
to bound the number of choices independently of $\lambda$.

\section{The algorithm for a compression step}\label{sec:algorithm}

Consider an active node with split graph $B$, available links
$\Lset$, remaining budget $m$ and terminal set $T$. Recall that
we want a completion of size at most $m$. The following lemma
is the main ingredient of our algorithm.

\begin{lemma}\label{lem:marks}
At an active node we can compute, in time
$2^{O(k\log k)}n^{O(1)}$, a set $\mathcal M\subseteq\Lset$ of
size $O(k^{12})$ with the following property. If the node admits
a completion of size at most $m$, then $\mathcal M$ contains a
link of a minimum completion.
\end{lemma}

The size bound holds also when there is no completion within
the budget. We describe the algorithm for computing $\mathcal M$
first. We prove the two assertions concerning $\mathcal M$
separately.

\subsection{Testing the endpoints of a link}\label{sec:options}

For each link $uv\in\Lset$, we consider both its orientations
$(u,v)$ and $(v,u)$. Let $\Oset$ be the set of all these
orientations. Fix an arbitrary total order $\prec$ on $\Oset$
at the beginning of the current node. We use this order for
\emph{all} the calls at this node. For $x=(u,v)\in\Oset$, let
$\linkof(x)=uv$. We say that $x$ leaves a set $M$ of ports if
$u^+\in M$ and $v^-\notin M$. We test $u^+$ for the tail and
$v^+$ for the head. The latter is the tail of the arc of the
opposite orientation. In particular, we will use $v^-$ to decide
if the arc leaves a set and $v^+$ to search for the second endpoint.

We make the following guesses. We choose a set $P\subseteq T$,
an output $p^+\in P$ and an input $t^-\in T\setminus P$, where
$p\ne t$. The set $P$ will be our guess for the terminal ports of
the set $U$ discussed in Section~\ref{sec:overview}. We begin
with the exclusion set $Z=\{t^-\}$. A local search may add
outputs to $Z$, but it never changes $P$, $p$ or $t$.

\stephead{The test for the tail.}
If $P\cap Z\ne\emptyset$, we stop the current local branch.
Otherwise, let $M$ be the least minimizer of $d_B$ among the
sets containing $P$ and avoiding $Z$. If $d_B(M)\geq\lambda$
or $u^+\notin M$, we stop the branch. Otherwise, we proceed
to test the head of $(u,v)$.

\stephead{The test for the head.}
We would like to distinguish $(u,v)$ from the earlier orientations
whose tails also pass the test. Accordingly, we define
\begin{equation}\label{eq:earlier}
 A=\{v'{}^+\mid (u',v')\in\Oset,\ (u',v')\prec (u,v),\
                         u'{}^+\in M\}.
\end{equation}
We invoke $\headtest(p,A,v^+)$. The procedure is given in
Section~\ref{sec:test}. It constructs a set of outputs disjoint
from $A$, using $p$ and $A$. It reports success if $v^+$ belongs
to this set. In this case, we mark the orientation $(u,v)$.

Suppose the test fails. The procedure returns a set $I\subseteq A$
of size $O(k^5)$. For each $w^+\in I$, we choose one orientation
$(u_w,w)\prec (u,v)$ with $u_w^+\in M$. Such an orientation exists
by~\eqref{eq:earlier}. We make a separate local call for each
$w^+\in I$, adding $u_w^+$ to the exclusion set $Z$ in this call.
If $I=\emptyset$, the branch stops. These calls do not buy any
link and do not decrease $m$. Algorithm~\ref{alg:mark} describes
the local search. All quantities of the current active node and
the order $\prec$ are available to the procedure.

\begin{algorithm}[!htbp]
\caption{$\marklink((u,v),P,p,Z)$}\label{alg:mark}
\begin{algorithmic}[1]
\If{$P\cap Z\ne\emptyset$}
   \State \Return
\EndIf
\State $M\gets$ the least minimizer of $d_B(X)$ subject to
       $P\subseteq X$ and $X\cap Z=\emptyset$
\If{$d_B(M)\geq\lambda$ or $u^+\notin M$}
   \State \Return
\EndIf
\State $A\gets\{v'{}^+\mid (u',v')\prec (u,v),\ u'{}^+\in M\}$
\State Run $\headtest(p,A,v^+)$
\If{the test succeeds}
   \State Mark $(u,v)$ and \Return
\EndIf
\State Let $I\subseteq A$ be the set returned by the failed test
\For{each $w^+\in I$}
   \State Choose one $(u_w,w)\prec(u,v)$ with $u_w^+\in M$
   \State $\marklink((u,v),P,p,Z\cup\{u_w^+\})$
\EndFor
\end{algorithmic}
\end{algorithm}

\begin{lemma}\label{lem:local}
For fixed $(u,v)$, $P$, $p$ and $t$, the local search starting
with $Z=\{t^-\}$ has depth at most $m$. If a call to $\headtest$
takes polynomial time and returns at most $O(k^5)$ outputs on
failure, the local search takes $2^{O(k\log k)}n^{O(1)}$ time.
\end{lemma}
\begin{proof}
Every set considered in the minimization contains $p^+$ and omits
$t^-$. It is therefore admissible and has value at least $\beta$.
In a call that branches, the value of the least minimizer is at
most $\lambda-1$. Every newly excluded port belongs to this
least minimizer, and hence to every minimizer of the current call.
Consequently, in every child either the constraints conflict or
the minimum increases by at least one. In particular, a path
with $r$ branching calls has $\beta+r-1\leq\lambda-1$.
It follows that $r\leq\lambda-\beta\leq m$.

Each branching call makes at most $O(k^5)$ recursive calls.
With the stated bound on the time taken by $\headtest$, the work
at each call, excluding its children, is polynomial. This proves
the running time bound.
\end{proof}

\subsection{Branching on the marked links}\label{sec:branch}

We start a local search for each orientation and each choice of
$P,p,t$. Let $\mathcal M$ consist of the underlying links of all
the marked orientations. A link occurs only once in $\mathcal M$,
irrespective of how many choices marked it or whether both of its
orientations were marked. We finish computing $\mathcal M$ before
making any recursive call that buys a link.

For each $e\in\mathcal M$, we add $e$ to the current graph,
remove it from $\Lset$ and decrease $m$ by one. We keep the same
terminals. If a child returns a completion, we add $e$ to it and
return the resulting set. We write $\fail$ for failure, to
distinguish it from the empty completion. In the pseudocode
$B+\{e\}$ contains both arcs of $e$.

\begin{algorithm}[!htbp]
\caption{$\solve(B,\Lset,m,T)$}\label{alg:solve}
\begin{algorithmic}[1]
\If{$B$ is $\lambda$-feasible}
   \State \Return $\emptyset$
\EndIf
\If{$m=0$}
   \State \Return $\fail$
\EndIf
\State $\beta\gets\max\{0,\lambda-m\}$
\If{$B$ is not $\beta$-feasible}
   \State \Return $\fail$
\EndIf
\State Fix $\prec$ on the orientations of $\Lset$ and clear the marks at this node
\For{each $(u,v)\in\Oset$}
  \For{each $P\subseteq T$, $p^+\in P$ and $t^-\in T\setminus P$ with $p\ne t$}
     \State $\marklink((u,v),P,p,\{t^-\})$
  \EndFor
\EndFor
\State $\mathcal M\gets\{\linkof(x)\mid x\text{ is marked at this node}\}$
\For{each $e\in\mathcal M$}
  \State $S\gets\solve(B+\{e\},\Lset\setminus\{e\},m-1,T)$
  \If{$S\ne\fail$}
     \State \Return $S\cup\{e\}$
  \EndIf
\EndFor
\State \Return $\fail$
\end{algorithmic}
\end{algorithm}

There are two different search trees in Algorithms~\ref{alg:mark}
and~\ref{alg:solve}. The first one restricts the possible tails
of earlier orientations. The second one buys links. In particular,
the number of leaves in the first tree does not multiply the
number of children at a node of the second tree. We will use
this distinction in the proof of Theorem~\ref{thm:main}.

Table~\ref{tab:calls} summarizes which choices we keep fixed in
the two searches. In particular, every local search at a main
node uses the same order on the orientations. The set of earlier
heads considered in a local call may nevertheless change when
we exclude another tail.

\begin{table}[!htbp]
\caption{The choices made in Algorithms~\ref{alg:mark}
and~\ref{alg:solve}. A main node is a call to $\solve$ and a local
call is a call to $\marklink$.}
\label{tab:calls}
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}l@{\quad}l@{\quad}>{\raggedright\arraybackslash}X@{}}
\hline
Where chosen & Notation & Meaning\\
\hline
Compression step & $R,T$ & Reference links and the ports of their endpoints.\\[2pt]
Main node & $B,\Lset,m$ & Current split graph, available links and remaining budget.\\[2pt]
           & $\beta,\prec$ & Lower bound on admissible cut values and the order of orientations.\\[2pt]
Start of a local search & $(u,v),P,p,t$ & Orientation under consideration, pinned ports and two vertices with $p^+\in P$ and $t^-\notin P$.\\[2pt]
Local call & $Z,M$ & Excluded ports and the least minimizer for $P,Z$.\\[2pt]
           & $A,I$ & Earlier heads obtained from $M$ and the subset returned if the head test fails.\\
\hline
\end{tabularx}
\end{table}
\FloatBarrier

\section{The test for the head of a link}\label{sec:test}

In this section we describe $\headtest(p,A,z)$. Here $p^+\in T^+$,
$A\subseteq\allout$ is the set of earlier heads in~\eqref{eq:earlier}
and $z$ is the output we are testing. We show that the procedure
runs in polynomial time and returns a small set $I\subseteq A$
on failure. In Sections~\ref{sec:chosen}--\ref{sec:strict} we
show why branching using $I$ suffices.

The procedure uses a rooted forest whose nodes contain copies of
$B$. The depth of a root is one. In the proof of correctness
we will compare a minimum completion with several smaller sets
of links. For a set with $d$ fewer links than a minimum
completion, we will use a path from a root to a node at depth
$d$. Different sets may use the same path. We first explain the
cut problem for a given forest and then show how to construct
the forest by solving cut problems on paths.

\subsection{The cut problem on a forest}\label{sec:forest}

Let $\forest$ be a rooted forest of depth at most $m$ with at most
$m\tau$ nodes. We denote the depth of a node $C$ by $\lev(C)$
and the parent of a nonroot node $C$ by $\parn(C)$. We call
$(C,x)$ the \emph{occurrence} of port $x$ at $C$. A choice of
sets $Y_C\subseteq\ports$ at the nodes specifies the set
$Y=\{(C,x)\mid C\in V(\forest),\,x\in Y_C\}$ of occurrences.
For such sets, union, intersection and containment can equivalently
be taken at each node.

Put $\omega=2m^2$ and $J=m\tau(\tau+1)\omega$. Denote the sum of
the arc capacities of $B$ by $c_B$. We use the same integer
\begin{equation}\label{eq:big}
 \Gamma= m\tau\big(c_B+2|\Lset|+\beta\big)+J+\omega+2
\end{equation}
in all tests at the current main node. This integer is larger
than every cut threshold used below and than the sum of all the
capacities of the first two types of arcs in the following
construction.

We construct a digraph $D_{\forest}$ on the occurrences.
Figure~\ref{fig:layers} illustrates the arcs between two nodes.
\begin{enumerate}
\item At each node $C$, put a copy of $B$ on the ports of $C$.
We call these arcs the \emph{base arcs}.
\item For each nonroot node $C$ with parent $D$, and each
$(u,v)\in\Oset$, add a unit arc from $(C,u^+)$ to $(D,v^-)$.
We call these arcs the \emph{delayed arcs}.
\item For every such $C,D$ and every output $x$, add an arc of
capacity $\Gamma$ from $(C,x)$ to $(D,x)$. We call these arcs
the \emph{vertical arcs}.
\end{enumerate}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \j/\lbl in {0/C,1/D}{
 \begin{scope}[shift={(0,2.55*\j)}]
 \draw[draw=arcblue!55,fill=layerfill,rounded corners=6pt]
    (-.82,-.6) rectangle (8.02,.6);
 \node at (-1.55,0) {$\lbl$};
 \node[port] (a\j) at (0,0) {$u^+$};
 \node[port] (b\j) at (2.15,0) {$u^-$};
 \node[port] (c\j) at (5.05,0) {$v^-$};
 \node[port] (d\j) at (7.2,0) {$v^+$};
 \draw[direct] (b\j)--node[above] {$1$}(a\j);
 \draw[direct] (c\j)--node[above] {$1$}(d\j);
 \end{scope}
}
\draw[direct] (a0)--node[left] {$\Gamma$}(a1);
\draw[direct] (d0)--node[right] {$\Gamma$}(d1);
\draw[linkarc] (a0)--node[pos=.33,above left] {$1$}(c1);
\draw[linkarc] (d0)--node[pos=.33,above right] {$1$}(b1);
\end{tikzpicture}
\caption{The two delayed arcs for the link $uv$ go from the child
$C$ to its parent $D$. A vertical arc joins two occurrences of the
same output. Inside each copy of $B$, only the gates of $u$ and
$v$ are shown.}
\label{fig:layers}
\end{figure}

For each node $C$, we are given a set $P_C\subseteq T$ of ports
to pin. We require $P_C\subseteq Y_C$ and $p^-\notin Y_C$ at
every node. In addition, $Y_C\cap A=\emptyset$ for every root
$C$. We minimize the outgoing cut value $d_{D_{\forest}}(Y)$
subject to these requirements. As in Section~\ref{sec:cuts},
we implement the requirements by arcs from a new source and to
a new sink, each of capacity $\Gamma$. Let
$\mu_{\forest}(A)$ denote the resulting minimum cut value,
with the pins and $p$ understood. If the pins conflict with the
exclusions, the value is at least $\Gamma$. We use only values
below $\Gamma$, or values truncated at a smaller threshold.
Whenever we refer to the \emph{ordinary cost} of a set $Y$, we
mean $d_{D_{\forest}}(Y)$, including the vertical arcs and
excluding the source and sink arcs.

If a cut has value less than $\Gamma$, then all the pins and
exclusions are respected. Moreover, no vertical arc leaves its
source side. Thus, for each nonroot $C$,
\begin{equation}\label{eq:vertical}
             Y_C\cap\allout\subseteq Y_{\parn(C)}\cap\allout .
\end{equation}
For any node $C$ with an output in $Y_C$, the set $Y_C$ is
admissible since $p^-$ is missing. Hence the base arcs at this
node contribute at least $\beta$. We will use the term
\emph{cost at $C$} for the contribution of all arcs of
$D_{\forest}$ with tail at $C$. In particular, the delayed arcs
from a child to its parent are counted at the child.

\subsection{Determining the nodes and their pins}\label{sec:low}

For $d\in[m]$, consider a path on $d$ nodes with one end as its
root. We refer to this rooted path as a \emph{chain}. For each
$r^+\in T^+\setminus\{p^+\}$ and each
$w\in T\setminus\{p^+,p^-\}$, pin $r^+$ and $w$ at depth $d$.
There are no other pins. We retain the exclusions specified
above. We call the test $(r^+,w,d)$ \emph{low} if the minimum
cut value is at most $\beta d+\omega$, and \emph{high} otherwise.
Taking $w=r^+$ gives a test with a single pin.

For each $d$ construct a graph $Q_d$ on the outputs $r^+$ for
which $(r^+,r^+,d)$ is low. Two distinct outputs $r^+$ and
$s^+$ are adjacent if $(r^+,s^+,d)$ is low. A low test for the
pair implies that the tests for the two outputs individually
are low, by removing a pin.

\begin{observation}\label{obs:nesting}
For $d\geq 2$, every component of $Q_d$ is contained in a
unique component of $Q_{d-1}$.
\end{observation}
\begin{proof}
Take a cut witnessing a low test for one or two outputs at
depth $d$. By~\eqref{eq:vertical}, these outputs also occur at
depth $d-1$. Remove the last node. The cost at that node was at
least $\beta$, and no arc from an earlier node goes to that node.
Thus the remaining cost is at most $\beta(d-1)+\omega$.
Every vertex and every edge of $Q_d$ therefore occurs in
$Q_{d-1}$. This proves the observation.
\end{proof}

For each connected component of $Q_d$, create a node $C$ at
depth $d$ and pin all the outputs of the component at $C$.
If $d\geq 2$, the parent of $C$ is the node given by
Observation~\ref{obs:nesting}. In addition, pin an input
$w\in T^-\setminus\{p^-\}$ at $C$ if $(r^+,w,d)$ is low for
at least one output $r^+$ of this component. These are all the
pins. This gives the \emph{initial forest}. It has at most
$m\tau$ nodes. Every node has a pinned output different from
$p^+$. There may be several roots, or the forest may be empty.

\begin{lemma}\label{lem:initial}
If the initial forest $\forest$ has $N$ nodes, then
$\beta N\leq\mu_{\forest}(A)\leq\beta N+J$.
\end{lemma}
\begin{proof}
The lower bound follows from the pinned output and the exclusion
of $p^-$ at every node, or from~\eqref{eq:big} if the cut has
value at least $\Gamma$. For the upper bound we construct a set
of occurrences satisfying all the requirements. If $N=0$, we
take the empty set. Otherwise, process the nodes in increasing
order of depth. Initially the set at each node is empty.

Consider a node $C$ at depth $d$. For a low test used at $C$,
take a witnessing cut on the chain of length $d$. Identify the
chain with the path from the root to $C$ in $\forest$, and
take the union of the current sets on this path with the sets
of the witness. This operation preserves all exclusions and
previously installed pins. It also preserves~\eqref{eq:vertical}.
For nodes outside the path, the only possible change in the
cost is on arcs entering the path. Enlarging a set at the head
of such an arc cannot increase its contribution.

Let $X$ denote the current sets restricted to the path and $D$
the digraph for the chain. If $Y$ is the witness, the increase
in the total cost is at most
\begin{equation}\label{eq:marginal}
 d_D(X\cup Y)-d_D(X)\leq d_D(Y)-d_D(X\cap Y)
                          \leq\beta d+\omega-d_D(X\cap Y).
\end{equation}
We now specify the witnesses and bound their contributions.
Choose an output $r^+$ of the component of $C$. First use a
witness for $(r^+,r^+,d)$. At every proper ancestor of $C$,
the output $r^+$ has already been pinned by the construction
of the components. By~\eqref{eq:vertical}, it also belongs to
the witness at each of these nodes. Hence $X\cap Y$ has base
cost at least $\beta(d-1)$, and the first operation increases
the total cost by at most $\beta+\omega$.

Next, take a spanning tree of the component rooted at $r^+$.
Process its edges in an order in which one endpoint has already
been installed at $C$. For each edge use a low witness for its
two endpoints. Finally, for each pinned input, use one low
witness pairing it with an output of the component. In each
of these operations, the two sets in the intersection in
\eqref{eq:marginal} share an output at $C$ and hence at every
node of the path. The increase is therefore at most $\omega$.

If the component has $a$ outputs and $b$ inputs are pinned
at $C$, the number of witnesses used is $1+(a-1)+b\leq\tau$.
Thus the total cost of the constructed set is at most
$\beta N+N\tau\omega\leq\beta N+J$. All pins have been
installed. This proves the upper bound.
\end{proof}

\subsection{Merging nodes}\label{sec:merge}

Compute the least minimizing set $Y$ in the initial forest.
Suppose two distinct nodes $C,D$ at the same depth have a common
output in $Y_C$ and $Y_D$. Identify $C$ and $D$. If they have
different parents, identify the parents as well. Continue in
this way until we reach a common ancestor or we have identified
two roots. The resulting node for each identified pair receives
the union of its two sets of pins. A child of either node now
has the identified node as its parent. We put just one copy of
$B$ at each resulting node and use the construction in
Section~\ref{sec:forest} for the new forest.

We recompute the least minimizer after each such operation. If
there are several choices of a pair to merge, we use the first
pair in a fixed order. Each operation reduces the number of nodes.

\begin{lemma}\label{lem:merge}
At every stage, if the current forest $\forest$ has $N$ nodes,
then $\beta N\leq\mu_{\forest}(A)\leq\beta N+J$. In the final
forest, for distinct nodes $C,D$ at the same depth, we have
$Y_C\cap Y_D\cap\allout=\emptyset$.
\end{lemma}
\begin{proof}
The bounds hold initially by Lemma~\ref{lem:initial}. Suppose
they hold before a merge. Let $Y$ be the current least minimizer.
For every pair to be identified, its two sets share an output,
by~\eqref{eq:vertical} and the choice of the initial pair.
Their intersection omits $p^-$. Thus, for each pair $C,D$,
\[
 d_B(Y_C\cup Y_D)\leq d_B(Y_C)+d_B(Y_D)-d_B(Y_C\cap Y_D)
               \leq d_B(Y_C)+d_B(Y_D)-\beta .
\]
At the new node take $Y_C\cup Y_D$, and at each node that is
not merged keep its old set. This respects all pins, exclusions
and vertical arcs. If a delayed arc from a merged node leaves
the new set, its tail was present at one of the two old nodes
and its head was absent from both corresponding parent sets.
The arc was therefore counted at least once before the merge.
Distinct new delayed arcs can be charged to distinct old arcs.
For any unmerged child the set at its parent can only grow.

If there are $j$ identified pairs, we have removed $j$ nodes
and saved at least $j\beta$ in the base cost. The new minimum
is at most $\beta(N-j)+J$. The lower bound follows again from
the pins and the exclusion of $p^-$. This proves the induction.
The disjointness assertion is the stopping condition.
\end{proof}

In the rest of the paper, the \emph{final forest} of a test
refers to this last forest, with its least minimizer $Y$. Let
$Y_1$ be the union of $Y_C$ over all roots $C$, with
$Y_1=\emptyset$ if the forest is empty. The procedure reports
success precisely when $z\in Y_1$. Since all the roots exclude
$A$, we have $Y_1\cap A=\emptyset$.

\subsection{The set returned on failure}\label{sec:certificate}

If $z\notin Y_1$, we want to retain only a small subset of $A$.
There are two things we need to preserve. The low tests determine
the initial forest and its pins. In addition, we need to preserve
the optimum in the particular final forest already constructed.

\begin{lemma}\label{lem:truncate}
Fix a forest, its pins and $p$. For an integer $b<\Gamma$, let
$f(D)=\min\{b,\mu_{\forest}(D)\}$ for $D\subseteq\allout$.
Then $f$ is nondecreasing and submodular. Given $A$, we can
find in polynomial time a set $I_f\subseteq A$ of size at most
$b-f(\emptyset)$ with $f(I_f)=f(A)$.
\end{lemma}
\begin{proof}
Adding exclusions cannot decrease a minimum cut value. Let
$D_1,D_2$ be two exclusion sets. If either of their values
under $f$ is $b$, then the submodular inequality follows from
monotonicity and the upper bound $b$. Otherwise take minimizing
sets $X_1,X_2$ for the two calls. Both have cost less than
$\Gamma$. Their intersection satisfies the exclusions for
$D_1\cup D_2$, and their union satisfies those for $D_1\cap D_2$.
Both sets retain the pins. By~\eqref{eq:uncross} applied to
the ordinary costs, we obtain
\[
 f(D_1)+f(D_2)\ \geq\ f(D_1\cup D_2)+f(D_1\cap D_2).
\]
Here the truncation on the right can only decrease the sum.

Start with $I_f=\emptyset$ and process the elements of $A$ in
any order. Add an element if and only if it strictly increases
the current value. If $x$ was skipped at a set $D$, then for
every $D'\supseteq D$ omitting $x$, submodularity gives
\[
 0\leq f(D'+x)-f(D')\leq f(D+x)-f(D)=0.
\]
Thus adding all the skipped elements at the end does not change
the value. Each selected element increases the integral value by
at least one. This gives the size bound, and all the values can
be computed using polynomially many minimum cut computations.
\end{proof}

Apply Lemma~\ref{lem:truncate} to each high test at depth $d$,
using $b=\beta d+\omega+1$. With no exclusions at the roots other
than $p^-$, the truncated value is at least $\beta d$. Indeed,
the pinned output at the last node must occur at every earlier
node whenever the value is below the truncation. Retain the
resulting set of at most $\omega+1$ outputs. Also apply
Lemma~\ref{lem:truncate} to the fixed final forest with
$b=\beta N+J+1$. Its truncated value at $\emptyset$ is at least
$\beta N$, giving at most $J+1$ outputs. Return the union $I$
of all the retained sets. We count the exclusion of an output
at all roots as one element.

\begin{lemma}\label{lem:cert}
The procedure $\headtest$ runs in polynomial time. On failure it
returns $I\subseteq A$ of size at most $m\tau^2(\omega+1)+J+1$.
Replacing $A$ by $I$ preserves every low and high test. In the
fixed final forest, $Y$ remains the least minimizer.
\end{lemma}
\begin{proof}
There are at most $m\tau^2$ tests on chains. The asserted size
bound follows by summing the bounds above. Each high test stays
high by monotonicity, since $I$ contains its retained set. Each
low test stays low since $I\subseteq A$. In particular the initial
forest and the pins are unchanged.

By Lemma~\ref{lem:merge}, the original final optimum is strictly
below its truncation. Thus the optimum in this same forest is
unchanged under $I$. The set $Y$ is still optimal. The new least
minimizer is therefore contained in $Y$. In particular it respects
all the old exclusions, and it still contains all the pins. It is
an old minimizer and hence contains $Y$. This proves equality.
We do not need the sequence of merges under $I$ to be the same
as the one under $A$.

A forest has at most $m\tau$ nodes, and there are at most
$m\tau$ merging operations. Each use of Lemma~\ref{lem:truncate}
requires $O(|A|+1)$ cut computations. All the digraphs and all
capacities, including~\eqref{eq:big}, have size polynomial in $n$
since $m\leq k\leq |L|$ and $\lambda\leq n-2$. This proves the
running time assertion.
\end{proof}

\subsection{An example of a local branch}\label{sec:example}

Let the current graph consist of two disjoint edges $ab$ and
$cd$. Take $\Lset=\{ac,bd,bc\}$, $m=k=\lambda=2$ and
$R=\{ac,bd\}$. Adding $R$ gives a cycle. All eight ports are
terminal ports. Suppose $(b,c)$ and $(a,c)$ are the first two
orientations in this order. We test $(a,c)$ with
$P=\{a^-,a^+\}$, $p=a$ and $t=c$.

Initially $Z=\{c^-\}$. The least minimizing set $M$ consists
of both ports of $a$ and $b$ and has value zero. Thus $A=\{c^+\}$.
The head test fails since $c^+$ is excluded at every root.
The single-output test for $c^+$ at depth one is high. If we
remove the exclusion, the two ports of $c$ give a cut of value
one, which is at most $\beta+\omega=8$. Hence the returned set
$I$ contains $c^+$.

The representative of $c^+$ is $(b,c)$, so we exclude $b^+$.
The new least minimizer consists of the two ports of $a$ and has
value one. Indeed, we must either cut $a^+b^-$ or include $b^-$
and cut its gate. We now have $A=\emptyset$. The single-output
test for $c^+$ at depth one is low, and $c^+$ is pinned at a
root. Thus the second call marks $(a,c)$. Neither of these
calls has spent any of the budget.
\FloatBarrier

\section{Choosing a link of a minimum completion}\label{sec:chosen}

Our aim in this section and the next three sections is to prove
the existence assertion in Lemma~\ref{lem:marks}. Fix an active
node that has a completion of size at most $m$. Let $s$ be the
minimum size of a completion. Since the node is active, we have
$1\leq s\leq m$. We first choose a particular orientation of a
link of a minimum completion. We will show that for suitable
guesses in Algorithm~\ref{alg:solve}, the tail test never discards
this orientation along at least one local branch.

\subsection{A minimum witness}\label{sec:witness}

Let $S$ be any minimum completion and let $e=uv\in S$. Since
$S-e$ is not a completion, $B+(S-e)$ has an admissible set of
value less than $\lambda$. Such a set is normalized. Adding $e$
increases its value by at most one and makes the graph
$\lambda$-feasible. It follows that $B+(S-e)$ is $h$-feasible,
where $h=\lambda-1$, and every $h$-shore of $B+(S-e)$ has
exactly one of $u^+v^-$ and $v^+u^-$ leaving it. Conversely, a
$\lambda$-shore of $B+S$ with one of these arcs leaving it
becomes an $h$-shore on deleting $e$.

For $x=(u,v)$ with $uv\in S$, define
\[
 \mathcal U(S,x)=
 \{X\subseteq\ports\mid u^+\in X,\ v^-\notin X,\
                              d_{B+S}(X)=\lambda\}.
\]
We call its members \emph{witnesses} for $x$ in $S$. By the
preceding argument and by taking mates, there is a witness for
each orientation of $e$. For any two members of $\mathcal U(S,x)$,
their intersection contains $u^+$ and their union omits $v^-$.
Both are admissible. As $B+S$ is $\lambda$-feasible,
\eqref{eq:uncross} implies that both have value $\lambda$.
Hence $\mathcal U(S,x)$ has a least member $U(S,x)$ and a
greatest member. The family for $(v,u)$ consists exactly of the
mates of the members of $\mathcal U(S,x)$.

Among all minimum completions $S$ and all orientations $x$ of
links of $S$, choose $S^\star$ and $y=(a,b)$ to minimize $|U(S,x)|$.
Among the choices attaining this minimum, choose $y$ as early as
possible in $\prec$. Any remaining tie can be broken arbitrarily.
Write
\begin{equation}\label{eq:choice}
 U=U(S^\star,y),\qquad F_0=S^\star\setminus\{ab\},\qquad O=U^*.
\end{equation}
In particular, $a^+\in U$, $b^-\notin U$ and $b^+\in O$.
We have $d_B(U)\leq d_{B+F_0}(U)=h$. Choose
$p^+\in T^+\cap U$ and $t^-\in T^-\setminus U$, which exist
by Observation~\ref{obs:terminals}. Since $U$ is normalized,
$p\ne t$. Also $p^-\notin O$ and $p^+\notin O$.

These choices are only for the analysis. Algorithm~\ref{alg:solve}
tries $y$ and $P=T\cap U$ together with the above $p,t$ without
computing $S^\star$ or $U$.

\subsection{An inequality for removing individual arcs}\label{sec:blocked}

The minimality of $U$ immediately gives information about cuts
in $B+S^\star$. The test for the tail, however, minimizes a cut
in $B$. Removing the arcs of $F_0$ may decrease the value of a
proper subset of $U$ more than it decreases the value of $U$.
We prove an inequality that accounts for these arcs. We state
the inequality for a general set $F$ since we will need it again
when proving correctness of the head test.

Let $F\subseteq\Lset$ and let $D_F=B+F$ be $h$-feasible.
Suppose there is a nonempty family $\mathcal W$ of $h$-shores
with a least member $W$ and a greatest member $Q$ such that
the $h$-shores of $D_F$ are exactly
\begin{equation}\label{eq:families}
       \mathcal W\ \cup\ \{X^*\mid X\in\mathcal W\}.
\end{equation}
Each member of $\mathcal W$ lies between $W$ and $Q$ under
inclusion. Each member of the other family contains $Q^*$ and
is contained in $W^*$. Since $Q$ omits an input, $Q^*$ contains
an output outside $Q$, by normalization of $Q$. Thus the two
families are disjoint. In particular,
\begin{equation}\label{eq:proper}
 d_{D_F}(X)\geq\lambda
 \quad\text{for every admissible }X\subsetneq W.
\end{equation}
Indeed, such an $X$ belongs to neither of the two families.

We consider the arcs of links in $F$. We call an arc $u^+v^-$
\emph{internal to $W$} if $u^+,v^-\in W$. In this case,
$u^-\in W$ as well. Hence neither arc of $uv$ leaves any member
of $\mathcal W$. By taking mates, neither arc leaves any
$h$-shore of $D_F$.

\begin{defn}[Blocked arc]\label{def:blocked}
An arc $u^+v^-$ of a link of $F$ internal to $W$ is
\emph{blocked} if there exists a $\lambda$-shore $C$ of $D_F$
such that $u^+\in C$, $v^-\notin C$ and
$\allin\subseteq C\cup W$. Otherwise the internal arc is
\emph{unblocked}.
\end{defn}

The definition concerns one orientation. In the following lemma
we delete only the indicated arcs. Later, when we change a set
of links, we will delete both orientations of a link.

\begin{lemma}\label{lem:blocked}
Suppose $D_F,\mathcal W,W,Q$ satisfy~\eqref{eq:families} and
the assumptions above it. Let $\mathcal J$ be the set of blocked
arcs of links of $F$ internal to $W$. For every $X\subsetneq W$
with $T\cap W\subseteq X$, we have $d_{D_F-\mathcal J}(X)\geq
\lambda$, where $D_F-\mathcal J$ is obtained by deleting the
individual arcs in $\mathcal J$.
\end{lemma}
\begin{proof}
Since $d_B(W)\leq h$, Observation~\ref{obs:terminals} implies
that $X$ contains a terminal output. It omits an input since
$X\subseteq W$. Let $\mathcal J_X$ consist of the arcs of
$\mathcal J$ leaving $X$. Each has capacity one. It suffices
to show that
\begin{equation}\label{eq:blockedtarget}
                 d_{D_F}(X)\geq\lambda+|\mathcal J_X|.
\end{equation}
If $\mathcal J_X$ is empty, this follows from~\eqref{eq:proper}.
For the rest of the proof write $d=d_{D_F}$.

\stephead{Passing to the mates.}
Let $P_0=W^*$, $Z_0=X^*$ and $S=Z_0\setminus P_0$.
Since $X\subsetneq W$, we have $P_0\subsetneq Z_0$. Moreover
$S$ contains no terminal port. To see this, if $x\in S$,
then $\op{x}\in W\setminus X$, and $T$ contains both ports
of each of its underlying vertices.

For every $e=u^+v^-\in\mathcal J_X$, let $C_e$ be a witness
for blockedness as in Definition~\ref{def:blocked}. Set
$D_e=C_e^*$ and let $f_e=v^+u^-$ be the mate of $e$. Then
$d(D_e)=\lambda$ and $f_e$ leaves $D_e$. The tail $v^+$ of
$f_e$ lies in $S$, since $v^-\in W\setminus X$. Its head
$u^-$ lies outside $Z_0$, since $u^+\in X$. Finally,
$D_e$ and $P_0$ have no output in common. This last assertion
follows from $\allin\subseteq C_e\cup W$.

\stephead{Choosing one input to omit.}
Among the inputs outside $Z_0$, choose an input $\eta$ contained
in the fewest sets $D_e$, counting one set for each arc $e$.
There is such an input since $X$ contains an output. Also
$\op{\eta}\in X\subseteq W$ and hence $\eta\in W$ by
normalization of $W$. Retain just the sets $D_e$ omitting
$\eta$.

We claim that, for every $e\in\mathcal J_X$, at least one
endpoint of $f_e$ is in a retained set. If $D_e$ was retained,
it contains the tail. Otherwise, $D_e$ contains $\eta$ but
omits the head $u^-$ of $f_e$. If no retained set contained
$u^-$, every set containing $u^-$ would contain $\eta$, and
$D_e$ would be an additional set containing $\eta$. This
contradicts the choice of $\eta$, since $u^-$ is an input
outside $Z_0$. The claim follows.

\stephead{Making the retained sets disjoint on outputs.}
As long as two retained sets have a common output, replace them
by their union. We show that every resulting set has value
$\lambda$. Suppose the two current sets are $D_1,D_2$.
Their intersection contains an output and their union omits
$\eta$. Neither set in $\{D_1\cap D_2,D_1\cup D_2\}$ can be a
member of $\mathcal W$, since both omit $\eta\in W$. Neither
can be in the other family in~\eqref{eq:families}, since both
contain an output and have no output in common with $P_0=W^*$.
Thus their values are at least $\lambda$. By
\eqref{eq:uncross}, both values are exactly $\lambda$.
The union still omits $\eta$ and shares no output with $P_0$.

Let $D_1,\ldots,D_r$ be the resulting sets, in any order.
They are pairwise disjoint on outputs, though they may have
common inputs. Each contains an output of $S$, since every
original retained set contained the tail of its corresponding
$f_e$. The assertion about the endpoints of every $f_e$
continues to hold.

\stephead{Counting the arcs.}
For $i\in[r]$, put $Z_i=Z_{i-1}\cup D_i$ and
$K_i=Z_{i-1}\cap D_i$. Then $K_i$ contains an output from $S$.
Every output in $K_i$ is in $S$, since $D_i$ shares no output
with $P_0$ or any earlier $D_j$. Also $\eta\notin K_i$.
Thus $K_i$ is admissible and contains no terminal output.
Observation~\ref{obs:terminals} gives $d_B(K_i)\geq\lambda$.
Writing $l_i$ for the number of arcs of links of $F$ leaving
$K_i$, we obtain $d(K_i)\geq\lambda+l_i$.

Let $b_i$ be the total capacity of arcs in both directions
between $Z_{i-1}\setminus D_i$ and $D_i\setminus Z_{i-1}$.
Since $d(D_i)=\lambda$, equality~\eqref{eq:uncross} gives
\begin{equation}\label{eq:blockedstep}
 d(Z_{i-1})=d(Z_i)+d(K_i)-\lambda+b_i
       \ \geq\ d(Z_i)+l_i+b_i.
\end{equation}
We show that $\sum_{i=1}^r(l_i+b_i)\geq|\mathcal J_X|$.
Fix $e\in\mathcal J_X$ and take the first $D_i$ containing
an endpoint of $f_e$. If it contains the tail, that tail
belongs to $K_i$, since it belongs to $Z_0$. The head is
outside $Z_{i-1}$ by the choice of $i$. Thus $f_e$ contributes
to $l_i$, including when both endpoints are in $D_i$.
If $D_i$ contains only the head, the tail belongs to
$Z_{i-1}\setminus D_i$ and the head to $D_i\setminus Z_{i-1}$.
The arc contributes to $b_i$. Distinct $e$ give distinct
arcs $f_e$, proving the desired bound.

Finally, $Z_r$ properly contains $P_0$ and omits $\eta$.
It is admissible. No member of the second family in
\eqref{eq:families} can properly contain $P_0$, and every
member of the first contains $\eta$. Thus $d(Z_r)\geq\lambda$.
Summing~\eqref{eq:blockedstep} and using symmetry in $D_F$,
we get
\[
 d(X)=d(Z_0)\geq d(Z_r)+\sum_{i=1}^r(l_i+b_i)
                  \geq\lambda+|\mathcal J_X|.
\]
This proves~\eqref{eq:blockedtarget} and hence the lemma.
\end{proof}

\subsection{Locating the tail of the chosen link}\label{sec:tail}

We return to the minimum completion $S^\star$ and the choice
$y=(a,b)$ in~\eqref{eq:choice}.

\begin{lemma}\label{lem:tailstrict}
For every $X\subsetneq U$ with $T\cap U\subseteq X$, we have
$d_B(X)>d_B(U)$.
\end{lemma}
\begin{proof}
The $h$-shores of $D_{F_0}=B+F_0$ are the witnesses for $y$
in $S^\star$ and their mates. Hence~\eqref{eq:families} holds
for $\mathcal W=\mathcal U(S^\star,y)$ with $W=U$.

We first show that every arc of a link of $F_0$ internal to
$U$ is blocked. Fix such an arc $u^+v^-$. There is a witness
$C\in\mathcal U(S^\star,(u,v))$ by minimality of $S^\star$.
Suppose $C\cup U$ omits an input. Then $C\cap U$ contains
$u^+$ and both $C\cap U$ and $C\cup U$ are admissible.
By $\lambda$-feasibility of $B+S^\star$ and~\eqref{eq:uncross},
both have value $\lambda$ in $B+S^\star$. But $C\cap U$ omits
$v^-\in U$. It is a witness for $(u,v)$ of cardinality less
than $|U|$, contradicting our choice of $y$. Thus $C\cup U$
contains every input.

The value of $C$ in $D_{F_0}$ is at most $\lambda$.
It cannot be $h$, since the internal arc $u^+v^-$ leaves $C$
and no such arc leaves an $h$-shore of $D_{F_0}$. Thus $C$ has
value $\lambda$ in $D_{F_0}$ and witnesses that the arc is
blocked.

Let $\mathcal J$ be the blocked arcs just considered, and let
$l$ be the number of arcs of links of $F_0$ leaving $U$. We
have $d_B(U)+l=h$. Any arc of $F_0$ that leaves $X$ and does
not leave $U$ is internal to $U$, so it is in $\mathcal J$.
Lemma~\ref{lem:blocked} now gives
\[
 d_B(X)+l\ \geq\ d_{D_{F_0}-\mathcal J}(X)
           \ \geq\ \lambda=h+1=d_B(U)+l+1.
\]
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:tail}
Consider a local call for $y$ with $P=T\cap U$ and with the
choices of $p,t$ made in Section~\ref{sec:witness}. If
$Z\cap U=\emptyset$, then the tail test passes and $U\subseteq M$.
\end{lemma}
\begin{proof}
The set $U$ contains $P$ and avoids $Z$. Thus the least
minimizer $M$ exists and has value at most $d_B(U)\leq h$.
If $M$ missed a port of $U$, the set $M\cap U$ would be a proper
subset of $U$ retaining $T\cap U$. By Lemma~\ref{lem:tailstrict},
$d_B(M\cap U)>d_B(U)$. Then~\eqref{eq:uncross} gives
$d_B(M\cup U)<d_B(M)$. As $M\cup U$ contains $P$ and avoids
$Z$, this contradicts minimality of the value of $M$.
Consequently $U\subseteq M$, and in particular $a^+\in M$.
\end{proof}

\section{Changing the set of links}\label{sec:states}

We now consider the other endpoint of $y=(a,b)$. By
Lemma~\ref{lem:tail}, whenever the exclusions avoid $U$, the
algorithm tests $b^+$ against the set $A$ of earlier heads in
\eqref{eq:earlier}. To see what we need from a failed test,
suppose it returns $I$ and that some $w^+\in I$ has the following
property. Every earlier orientation $(u,w)$ has $u^+\notin U$.
Then excluding the tail of any representative for $w^+$ gives
a child in which the exclusions still avoid $U$.

We will define a set $X_1$ of outputs and inputs containing
$b^+$ such that every output in $X_1$ has the property above.
Subsequently, we will show that a failed test for $b^+$ must
return a set $I$ intersecting $X_1$. We use the reverse
orientation $(b,a)$ of the chosen link and the set $O=U^*$.

\subsection{The states used in the proof}\label{sec:moves}

For $F\subseteq\Lset$ of size less than $s$, recall that
$D_F=B+F$ and put $\sigma(F)=s-|F|$. We start at $F_0$ and
consider sets $F$ obtained by the two operations below. We call
each such set a \emph{state}. The following properties will hold
at every state.
\begin{enumerate}
\item $D_F$ is $h$-feasible.
\item The family $\mathcal W_F$ of $h$-shores of $D_F$ contained
in $O$ has a least member $W_F$ and greatest member $O$.
The other $h$-shores are exactly the mates of its members.
\item For every link with an orientation leaving $O$, the link
belongs to $F$ if and only if it belongs to $F_0$.
\end{enumerate}
These properties hold for $F_0$. Indeed, $\mathcal W_{F_0}$
is the family of witnesses for $(b,a)$ in $S^\star$. Its greatest
member is the mate of the least witness for $(a,b)$, and every
member contains $b^+$. Each of its mates contains $U$. Since
$a^+\in U\setminus O$, none of the mates is contained in $O$.

The following are the two operations. Either orientation of the
link may be used to satisfy an operation.
\begin{enumerate}
\item \emph{Addition.} If $\sigma(F)\geq 2$, $e=uv\in\Lset\setminus F$
and $u^+\in W_F$, pass from $F$ to $F+e$.
\item \emph{Deletion.} If $e=uv\in F$ and $u^+v^-$ is internal
to $W_F$ and unblocked in $D_F$, pass from $F$ to $F-e$.
\end{enumerate}
In the second operation we use Definition~\ref{def:blocked}
with $W=W_F$. The operation removes the undirected link $e$.
In particular it removes both $u^+v^-$ and $v^+u^-$.

\begin{lemma}\label{lem:moves}
Both operations preserve the three properties of a state.
In an addition using $(u,v)$ we have
$W_F\cup\{v^-\}\subseteq W_{F+e}$. In a deletion using
$(u,v)$ we have $u^+\in W_{F-e}\subseteq W_F$.
\end{lemma}
\begin{proof}
Assume that the properties hold at $F$.

\stephead{Addition.}
Suppose first that $v^-\notin O$. Then $u^+v^-$ leaves
every member of $\mathcal W_F$ and the opposite arc leaves
every mate of such a member. Adding $e$ increases the value
of every $h$-shore. Since $D_F$ is $h$-feasible and costs
are integral, $F+e$ would be a completion. But
$|F+e|=|F|+1<s$ as $\sigma(F)\geq 2$. This contradicts the
definition of $s$. Thus $v^-\in O$.

Every member of $\mathcal W_F$ contains $u^+$ and hence also
$u^-$. The reverse arc $v^+u^-$ cannot leave any of them.
The members which remain $h$-shores after the addition are
exactly those containing $v^-$. In particular, $O$ remains an
$h$-shore. No new $h$-shore is created by adding arcs. The
surviving members contain $W_F\cup\{v^-\}$ and are contained
in $O$. Their intersections and unions are admissible, since
they share $u^+$ and omit $p^-$. By~\eqref{eq:uncross}, they
are closed under both operations, giving the asserted least
and greatest members. The other surviving shores are precisely
their mates. Neither orientation of $e$ leaves $O$, and
$|F+e|<s$. All the required properties follow.

\stephead{Deletion.}
Suppose $u^+v^-$ is internal to $W_F$ and unblocked. Neither
orientation of $e$ leaves any old $h$-shore, by the observation
preceding Definition~\ref{def:blocked}. All old $h$-shores
therefore retain their value. If an admissible set had value
less than $h$ after the deletion, it would be normalized.
Restoring $e$ could increase its value by at most one. Hence
it would have been an old $h$-shore with an arc of $e$ leaving
it, which is impossible. This proves $h$-feasibility.

Consider a new $h$-shore $C$ after the deletion. Before the
deletion its value was $\lambda$, since it is normalized and
one of the two arcs of $e$ left it. Taking the mate if necessary,
assume that $u^+v^-$ left $C$. Since this arc is unblocked,
$C\cup W_F$ omits an input. The intersection $C\cap W_F$
contains $u^+$ and misses $v^-\in W_F$. It is an admissible
proper subset of $W_F$. By~\eqref{eq:proper} its value in
$D_F$ is at least $\lambda$. It follows that
\[
 d_{D_F}(C\cup W_F)
 \leq d_{D_F}(C)+d_{D_F}(W_F)-d_{D_F}(C\cap W_F)
 \leq \lambda+h-\lambda=h .
\]
Thus $C\cup W_F$ is an old $h$-shore. It contains $W_F$,
so it cannot be contained in $W_F^*$, since an output of $W_F$
is outside $W_F^*$. It belongs to $\mathcal W_F$ and is
contained in $O$. In particular $C\subseteq O$.

Consequently all the old members of $\mathcal W_F$ and the
new shores oriented as above contain $u^+$ and are contained
in $O$. The mates of these sets contain $O^*=U$ and cannot be
contained in $O$. These are all the $h$-shores after deletion.
Uncrossing the members contained in $O$, using the common output
$u^+$ and the common omitted input $p^-$, gives a least member
$W_{F-e}$. It contains $u^+$ and is contained in the old member
$W_F$. The greatest member is still $O$. Since neither arc of
$e$ leaves $O$, the last property also holds.
\end{proof}

Let $\Fset$ consist of the states reachable from $F_0$ by a
finite sequence of these operations, including the empty sequence.
This is a finite family of subsets of $\Lset$. If a state is
reached by two sequences, its family $\mathcal W_F$ and its
least member are the same, since both are defined by $D_F$
and the fixed set $O$. The algorithm never enumerates $\Fset$.

\subsection{Excluding the earlier orientations}\label{sec:order}

Put $X_1=\bigcup_{F\in\Fset}W_F$. Since $b^+\in W_{F_0}$, we
have $b^+\in X_1$. Each $W_F$ contains a terminal output and
omits a terminal input by Observation~\ref{obs:terminals}.

\begin{lemma}\label{lem:order}
There is no orientation $(u,v)\prec y$ with $u^+\in U$ and
$v^+\in X_1$.
\end{lemma}
\begin{proof}
Suppose such an orientation exists, and take a state $F$ with
$v^+\in W_F$. Put $e=uv$. As $u^+\in U$, we have $u^-\notin O$.
Thus $v^+u^-$ leaves $O$ and every member of $\mathcal W_F$,
and $u^+v^-$ leaves every member of the mate family.

First suppose $e\in F$. By the third property of a state,
$e\in F_0$. Since $v^+\in O=U^*$, we have $v^-\notin U$.
Thus $U$ is a witness for $(u,v)$ in $S^\star$ and
$U(S^\star,(u,v))\subseteq U$. A strict containment contradicts
the minimum cardinality in the choice of $y$. Equality
contradicts the choice of the earliest orientation.

Now suppose $e\notin F$. Adding $e$ increases the value of
every $h$-shore of $D_F$. Hence $F+e$ is a completion of size
at most $s$. It must be a minimum completion. The witnesses
for $(u,v)$ in this completion are exactly the mates of the
members of $\mathcal W_F$. Indeed, deleting $e$ decreases the
value of any such witness to $h$, and the arc $u^+v^-$ leaves
precisely the mate family among the $h$-shores. Its least
witness is therefore $O^*=U$. This again contradicts the
choice of $y$ among \emph{all} minimum completions.
\end{proof}

The last case explains why we choose $y$ over all minimum
completions. A change of the links may give a different
minimum completion with the same least witness.

\section{Placing the states in the forest}\label{sec:placement}

Consider a call to $\headtest(p,A,b^+)$ for the choice of $p$
in Section~\ref{sec:witness}. Suppose that the call fails and
returns $I$. We want to show that $I\cap X_1\ne\emptyset$.
Throughout this section we assume, for a contradiction, that
$I\cap X_1=\emptyset$.

Recall that $Y$ is the least minimizing set of the final forest
$\forest$ constructed with the exclusions $A$. By
Lemma~\ref{lem:cert}, we can use $I$ as the set of exclusions in
the chain tests without changing the initial forest or its pins.
We keep the final forest constructed under $A$. The same lemma
ensures that $Y$ is optimal in this forest under $I$. We will
show that $Y$ has to contain an occurrence of $b^+$ at a root.

Say that a state $F\in\Fset$ \emph{contributes at depth $d$} if
$1\leq d\leq\sigma(F)$. We have $\sigma(F)\leq s\leq m$.
We first show that all the terminal ports of $W_F$ are pinned
at a common node at every depth at which $F$ contributes.

\subsection{Cuts on a chain}\label{sec:chainwitness}

Simply taking $W_F$ at each node of a chain may be too expensive.
The base cost is at most $h$, but delayed arcs of links outside
$F$ may leave the chosen sets. We use the addition operation
of Section~\ref{sec:moves} to account for these arcs.

\begin{lemma}\label{lem:chain}
If $F$ contributes at depth $d$, there are sets
$Z^F_1,\ldots,Z^F_d$ on the chain of length $d$ satisfying the
following properties.
\begin{enumerate}
\item $W_F\subseteq Z^F_d\subseteq\cdots\subseteq Z^F_1\subseteq O$
and $Z^F_1\cap I=\emptyset$.
\item The cost at each node of the chain is at most $h$, including
all delayed and vertical arcs from that node.
\end{enumerate}
\end{lemma}
\begin{proof}
For $j\in[d]$, let $\Fset_j(F)$ consist of the states $F'$
reachable from $F$ using only additions, possibly no additions,
such that $\sigma(F')\geq j$. Put
\[
                  Z^F_j=\bigcup_{F'\in\Fset_j(F)} W_{F'} .
\]
The state $F$ belongs to each of these families and
$\Fset_j(F)\subseteq\Fset_{j-1}(F)$ for $j\geq 2$. Each
$W_{F'}$ is contained in $O$ and in $X_1$. This proves the
first assertion. In particular, none of the sets contains
$p^-$, and no vertical arc leaves the chosen sets.

We first verify that $d_{D_F}(Z^F_j)=h$. For every
$F'\in\Fset_j(F)$, we have $F\subseteq F'$ and hence
\[
 h\leq d_{D_F}(W_{F'})\leq d_{D_{F'}}(W_{F'})=h.
\]
Furthermore, $W_F\subseteq W_{F'}$ by Lemma~\ref{lem:moves}.
The sets being united share an output of $W_F$ and omit $p^-$.
Repeated application of~\eqref{eq:uncross} and $h$-feasibility
of $D_F$ therefore proves the equality.

For $j\geq 2$, consider a delayed arc for an orientation $(u,v)$
with $u^+\in Z^F_j$ and $v^-\notin Z^F_{j-1}$. Choose
$F'\in\Fset_j(F)$ with $u^+\in W_{F'}$. Put $e=uv$.
If $e\notin F'$, we may add it since $\sigma(F')\geq j\geq 2$.
By Lemma~\ref{lem:moves}, $v^-\in W_{F'+e}$, and $F'+e$ belongs
to $\Fset_{j-1}(F)$. This contradicts the choice of the arc.
If $e\in F'\setminus F$, the arc $u^+v^-$ leaves $W_{F'}$,
since $W_{F'}\subseteq Z^F_{j-1}$. This would give
$d_{D_{F'}}(W_{F'})>d_{D_F}(W_{F'})$, again a contradiction.

Thus $e\in F$. Since $Z^F_j\subseteq Z^F_{j-1}$, its arc
$u^+v^-$ leaves $Z^F_j$ in $D_F$. Distinct delayed arcs from
level $j$ are accounted for by distinct arcs of links of $F$
leaving $Z^F_j$. Together with the base arcs, their contribution
is at most $d_{D_F}(Z^F_j)=h$. At level one there are no
delayed arcs going out, so the same bound holds there.
\end{proof}

\begin{lemma}\label{lem:locate}
For every state $F$ contributing at depth $d$, the terminal
outputs of $W_F$ belong to a single connected component of
$Q_d$. All the terminal inputs of $W_F$ are pinned at the
node of that component. If $F,F'$ both contribute at depth $d$
and $W_F,W_{F'}$ have a common output, they give the same
component at depth $d$.
\end{lemma}
\begin{proof}
The set $W_F$ contains a terminal output. It contains neither
$p^+$ nor $p^-$ since it is contained in $O$. For any
$r^+\in T^+\cap W_F$ and $w\in T\cap W_F$, the sets of
Lemma~\ref{lem:chain} witness a cut under $I$ for the test
$(r^+,w,d)$. Its value is at most $hd\leq\beta d+\omega$,
since $d\leq m$ and $h-\beta\leq m-1$. This test is also low
under $A$. The first two assertions follow from the definition
of the components and their pins.

Now let $W_F$ and $W_{F'}$ share an output, possibly a
nonterminal one. At each level $j$ take $Z^F_j\cup Z^{F'}_j$.
These sets still respect the exclusions under $I$ and the
vertical arcs. At level $j$, the two sets being united share
the given output and omit $p^-$. The intersection therefore
has base cost at least $\beta$. By~\eqref{eq:uncross}, the
base cost of their union is at most the sum of their base
costs minus $\beta$. Any delayed arc leaving the union was
counted for at least one of the two choices. It follows that
the total cost is at most
\[
               (2h-\beta)d=\beta d+2(h-\beta)d
                    \leq\beta d+2m^2=\beta d+\omega.
\]
Choose a terminal output in each of $W_F$ and $W_{F'}$.
If the outputs are distinct, this is a low test for their
pair, under $I$ and hence also under $A$. They are adjacent in
$Q_d$. If they coincide, the two components already have a
common vertex. This proves the last assertion.
\end{proof}

\subsection{The sets at the nodes of the final forest}\label{sec:copied}

For each contributing $F$ at depth $d$, let $C_d(F)$ be the
node of the final forest to which the component in
Lemma~\ref{lem:locate} belongs after the merges. This node is
well-defined. The nodes $C_1(F),\ldots,C_{\sigma(F)}(F)$
form a path from a root. Indeed, an output of $T\cap W_F$
occurs in the component at every such depth. The initial forest
joins these components by parent edges, and a merge identifies
the corresponding ancestors as well. Furthermore, if an addition
or a deletion changes $F$ into $F'$, then
\begin{equation}\label{eq:colocate}
 C_d(F)=C_d(F')\qquad
       \text{whenever } d\leq\min\{\sigma(F),\sigma(F')\}.
\end{equation}
This follows from Lemmas~\ref{lem:moves} and~\ref{lem:locate},
since the two least shores are nested and share an output.

For a node $C$ of depth $d$, define
\begin{equation}\label{eq:V}
 V_C=\bigcup_{\substack{F\in\Fset,\ \sigma(F)\geq d\\ C_d(F)=C}} W_F,
 \qquad
 V=\{(C,x)\mid C\in V(\forest),\ x\in V_C\}.
\end{equation}
A node to which no state is assigned has $V_C=\emptyset$.
We record the following consequences.
\begin{enumerate}
\item $V_C\cap T\subseteq P_C$ for every $C$. The reverse
inclusion need not hold.
\item If $C$ is a nonroot, then $V_C\subseteq V_{\parn(C)}$.
In particular, no vertical arc leaves $V$.
\item Every $V_C$ omits $p^-$ and every root set avoids $I$.
Also $b^+$ occurs in $V$ at the root $C_1(F_0)$.
\item At any one depth, the sets $V_C$ of different nodes are
disjoint on outputs, by Lemma~\ref{lem:locate}.
\end{enumerate}
The first assertion holds because the pins are retained in a
merge. The second follows from the paths just described. For
the third assertion, use $W_F\subseteq O\cap X_1$ and
$b^+\in W_{F_0}$. In particular, under our assumption
$I\cap X_1=\emptyset$ the forest cannot be empty.

The set $V$ need not contain all the pins of the forest. We
will compare $Y$ with $Y\cup V$, which does contain all of them.
To carry out this comparison by~\eqref{eq:uncross}, we need
to show that a proper subset of $V$ keeping its terminal
occurrences has strictly larger ordinary cost. We prove this
next.

\section{Why the head test suffices}\label{sec:strict}

We retain the notation of Section~\ref{sec:placement}. In
particular $I\cap X_1=\emptyset$ is still our assumption for
a contradiction. We first examine the arcs leaving the least
shore of one state. We then show how to combine the inequalities
for several states, even when a port belongs to more than one
of their least shores.

\begin{lemma}\label{lem:gates}
If $W_F$ contains a nonterminal port, then every arc of $D_F$
leaving $W_F$ is a gate.
\end{lemma}
\begin{proof}
Every proper admissible subset of $W_F$ has value at least
$\lambda$ in $D_F$ by~\eqref{eq:proper}. Suppose that $W_F$
contains just one output $u^+$. It contains $u^-$ by normalization.
If it also contained $v^-$ for some $v\ne u$, removing $v^-$
would save its gate and expose at most one edge arc, namely
$u^+v^-$. Here we use the fact that the underlying graph is
simple. The remaining set would be admissible of value at most
$h$, a contradiction. Thus $W_F=\{u^+,u^-\}$. The output
$u^+$ is terminal by Observation~\ref{obs:terminals}, and so
is $u^-$. This case cannot occur under the hypothesis.

Hence $W_F$ contains at least two outputs. If an edge arc
$u^+v^-$ left $W_F$, deleting $u^+$ would save at least one
unit and expose at most the gate $u^-u^+$. The resulting set
would still be admissible and have value at most $h$. This
is again a contradiction. The arcs of capacity $\lambda+1$
do not leave $W_F$ by normalization, proving the claim.
\end{proof}

\begin{lemma}\label{lem:strict}
For every nonempty set $S\subseteq V$ containing no occurrence
of a terminal port, we have
$d_{D_{\forest}}(V\setminus S)>d_{D_{\forest}}(V)$.
\end{lemma}
\begin{proof}
Let $D$ be obtained from $D_{\forest}$ by omitting the vertical
arcs. Since no vertical arc leaves $V$, it suffices to prove the
inequality in $D$. In this proof we distinguish unit copies of
every arc of capacity greater than one. For $R'\subseteq V$, put
$\Delta(R')=d_D(V\setminus R')-d_D(V)$. We will find a proper
subset $R'$ of $S$ with $\Delta(S)\geq\Delta(R')+1$. Since
$\Delta(\emptyset)=0$, the result will follow by induction on
$|S|$.

We briefly explain how we will obtain the increase of one.
We partition $S\setminus R'$ into groups. In each group we
find at least one more arc entering the group than the number
of gates that we may save by removing it. Some of these entering
arcs may come from other groups. We account for the base arcs
of this kind using gates that we do not save. For the delayed
arcs we show that the corresponding edges between the groups
form a forest. Thus if there are $g$ groups, we lose at most
$g-1$ of the $g$ extra units.

\stephead{Assigning a state to each occurrence.}
An occurrence $(C,x)\in V$ at depth $d$ is \emph{supported} by
a state $F$ if $\sigma(F)\geq d$, $C_d(F)=C$ and $x\in W_F$.
Its \emph{deficit} is
\[
       \rho(C,x)=\max\{\sigma(F)-d\mid F\text{ supports }(C,x)\}.
\]
The maximum exists and is nonnegative by~\eqref{eq:V}. If a
state supports an occurrence, it also supports the corresponding
occurrences at all ancestors. In particular, its contribution to
the deficit increases by one at each step towards the root.

Fix an order of the undirected links of $\Lset$ and write each
state as its incidence vector in this order. Use the lexicographic
order $\leq_{\rm lex}$ on these vectors. We will use the fact
that, for $e\notin F\cup F'$,
\begin{equation}\label{eq:lex}
 F\leq_{\rm lex} F'\quad\Longleftrightarrow\quad
                    F+e\leq_{\rm lex} F'+e .
\end{equation}
Indeed the same coordinate changes from zero to one in both
vectors.

Let $\delta$ be the largest deficit of an occurrence in $S$.
Let $M'$ consist of the occurrences in $S$ of deficit $\delta$,
and put $R'=S\setminus M'$. For each occurrence of $M'$ choose
the lexicographically first state attaining its deficit. For
any state $F$ chosen in this way, all the occurrences choosing
it are at the same depth $d_F=\sigma(F)-\delta$ and in the same
node $C(F)=C_{d_F}(F)$. Let
\[
 S_F=\{x\mid (C(F),x)\in M'\text{ and its chosen state is }F\}.
\]
Write $\mathcal G$ for the set of chosen states and $g=|\mathcal G|$.
The $g$ nonempty groups of occurrences partition $M'$. The
sets $S_F$ are sets of ports. A port at two different nodes
gives two different occurrences. Each $S_F$ is a subset of
$W_F$ and contains no terminal port.

\stephead{The difference to be bounded.}
In going from $V\setminus R'$ to $V\setminus S$, we remove
exactly $M'$. Consequently,
\begin{equation}\label{eq:difference}
 \Delta(S)-\Delta(R')
 =d_D(V\setminus S,M')-
   d_D\bigl(M',\,R'\cup(V(D)\setminus V)\bigr).
\end{equation}
We call the arcs in the second term the \emph{subtracted arcs}.
For each $F\in\mathcal G$, let $c_F$ be the number of gates
of $D_F$ leaving $W_F$ with tail in $S_F$. We regard each
of these gates as a particular base arc at $C(F)$.

We first show that every subtracted arc is among these gates.
Take an arc with tail $(C(F),x)$, where $x\in S_F$. If it is
a base arc with head port in $W_F$, its head belongs to $V$
and has deficit at least $\delta$, as witnessed by $F$.
Hence its head cannot be in $R'$. Any base arc that is
subtracted must therefore leave $W_F$, so it is one of the
$c_F$ gates by Lemma~\ref{lem:gates}.

Suppose now that the arc is delayed, for $(u,v)$, where
$x=u^+$ and $e=uv$. Put $d=d_F$. Then $d\geq 2$, and the head
is the occurrence of $v^-$ at the parent of $C(F)$. If $e\in F$,
we have $v^-\in W_F$ by Lemma~\ref{lem:gates}. The state $F$
supports the head with deficit at least
$\sigma(F)-(d-1)=\delta+1$. If $e\notin F$, we may add $e$,
since $\sigma(F)\geq d\geq 2$. The state $F+e$ contains $v^-$
in its least shore by Lemma~\ref{lem:moves}. It contributes
at depth $d-1$ at the parent of $C(F)$ by~\eqref{eq:colocate}.
It supports the head with deficit at least
$\sigma(F+e)-(d-1)=\delta$. In either case the head is in $V$
and outside $R'$. Thus no delayed arc is subtracted.

\stephead{Finding arcs into each group.}
Fix $F\in\mathcal G$. Denote by $\mathcal J_F$ the blocked
arcs of links of $F$ internal to $W_F$. Lemma~\ref{lem:blocked}
applies to $W_F\setminus S_F$, since $S_F$ is nonempty and
contains no terminal port. It gives
\[
              d_{D_F-\mathcal J_F}(W_F\setminus S_F)\geq\lambda.
\]
By Lemma~\ref{lem:gates}, all arcs leaving $W_F$ are gates.
Their total capacity is $h$, and precisely $c_F$ of them have
tail in $S_F$. No such gate is deleted in $\mathcal J_F$.
Hence the number of arcs from $W_F\setminus S_F$ to $S_F$
in $D_F-\mathcal J_F$ is at least
\begin{equation}\label{eq:surplus}
                       \lambda-(h-c_F)=c_F+1.
\end{equation}

For each of these arcs we specify a \emph{candidate arc} in
$D$ entering the group of $F$.
\begin{enumerate}
\item If it is a base arc, take its copy at $C(F)$.
\item Otherwise it is the arc $u^+v^-$ of a link $e=uv\in F$.
It is internal to $W_F$ and unblocked. We can therefore delete
$e$ and obtain a state $F-e$ with $u^+\in W_{F-e}$. Since
$\sigma(F-e)=\sigma(F)+1$, this state contributes at depth
$d_F+1\leq s\leq m$. Its node there is a child of $C(F)$ by
\eqref{eq:colocate}. Take the delayed arc from $u^+$ in this
child to $v^-$ in $C(F)$. See Figure~\ref{fig:delayed}.
\end{enumerate}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[rounded corners=5pt,fill=layerfill,draw=arcblue!58]
  (-.7,.60) rectangle (4.15,-.60);
\draw[rounded corners=5pt,fill=layerfill,draw=arcblue!58]
  (-.7,-1.64) rectangle (4.15,-2.84);
\node[anchor=east] at (-.87,0) {Parent at depth $d$};
\node[anchor=east] at (-.87,-2.24) {Child at depth $d+1$};
\node[port] (u) at (0,0) {$u^+$};
\node[port] (v) at (3.45,0) {$v^-$};
\node[port] (a) at (0,-2.24) {$u^+$};
\draw[direct] (u)--node[above] {Arc of $e$ in $D_F$}(v);
\draw[linkarc] (a)--node[sloped,below,fill=white,inner sep=1.3pt]{Delayed arc in $D$}(v);
\node[anchor=west] at (4.4,.21) {State $F$};
\node[anchor=west] at (4.4,-.26) {$\sigma(F)-d=\delta$};
\node[anchor=west] at (4.4,-2.03) {State $F-e$};
\node[anchor=west] at (4.4,-2.5) {$\sigma(F-e)-(d+1)=\delta$};
\end{tikzpicture}
\caption{Choosing a candidate for an unblocked arc of $e=uv$,
where $d=d_F$. The solid arc is used in the count
in~\eqref{eq:surplus}. In the forest we use the dashed arc
instead. Its tail is supported by $F-e$ at the child, and its
head still belongs to the group of $F$ at the parent.}
\label{fig:delayed}
\end{figure}

Both kinds of candidates have their head in $M'$ and their
tail in $V$. Candidates of different groups are distinct, as
their head occurrences are in different groups. Within a group
the base arcs are distinct, and different link arcs give
different delayed arcs. Summing~\eqref{eq:surplus} over the
groups gives at least $\sum_{F\in\mathcal G}c_F+g$ distinct
candidates.

A candidate contributes to the first term of~\eqref{eq:difference}
unless its tail belongs to $S$. In the latter case its tail
belongs to $M'$. Indeed, for a base candidate the state $F$
supports the tail with value $\sigma(F)-d_F=\delta$. For a
delayed candidate the state $F-e$ supports it with value
$\sigma(F-e)-(d_F+1)=\delta$. Since $\delta$ is the maximum
over $S$, the deficit at the tail must equal $\delta$.

\stephead{Base candidates that do not contribute.}
Consider such a candidate with head in the group of $F$ and
tail in the group of $F'$. The tail port is in $W_F\setminus S_F$.
Since $F$ also attains the deficit at the tail, the chosen
state $F'$ strictly precedes $F$ in lexicographic order.
If the head port were in $W_{F'}$, the head would also have
preferred $F'$ to $F$, since both occurrences are at the same
node. Thus the arc leaves $W_{F'}$. By Lemma~\ref{lem:gates},
it is one of the $c_{F'}$ gates. It cannot be a subtracted arc
since its head belongs to $M'$. Each counted gate has a single
tail occurrence with a single chosen state. Therefore, writing
$n_0$ for the number of base candidates that do not contribute
and $n_-$ for the number of subtracted arcs, we have
\begin{equation}\label{eq:gatebudget}
                  n_0+n_-\leq\sum_{F\in\mathcal G}c_F.
\end{equation}

\stephead{Delayed candidates that do not contribute.}
Consider a delayed candidate for $e=uv$ with head $v^-$ in
the group of $F$ at depth $d=d_F$ and tail $u^+$ in the group
of $F'$ at depth $d+1$. Since $F-e$ attains the deficit at
the tail, we have $F'\leq_{\rm lex} F-e$. We claim that
\begin{equation}\label{eq:exception}
                              F'=F-e .
\end{equation}
If $e\in F'$, Lemma~\ref{lem:gates} implies $v^-\in W_{F'}$,
as $u^+\in W_{F'}$. Thus $F'$ would support the head at the
parent with value $\sigma(F')-d=\delta+1$, a contradiction.
So $e\notin F'$. Since $\sigma(F')\geq d+1\geq 2$, we can add
$e$ to $F'$. By Lemma~\ref{lem:moves} and~\eqref{eq:colocate},
the state $F'+e$ supports the head at depth $d$ with value
$\delta$. By the choice at the head, $F\leq_{\rm lex} F'+e$.
But $F'\leq_{\rm lex}F-e$ gives $F'+e\leq_{\rm lex} F$
by~\eqref{eq:lex}. This proves~\eqref{eq:exception}.

Form an undirected multigraph $K$ on $\mathcal G$. For each
delayed candidate that does not contribute, join $F$ to $F-e$
as in~\eqref{eq:exception} and label this edge by the undirected
link $e$. We keep possible parallel edges for now. The endpoint
$F$ is associated with the parent $C(F)$ and $F-e$ with its
child $C(F-e)$. We refer to $C(F)$ as the \emph{upper node} of
the edge. Notice that the candidate arc itself is directed from
the child to the parent.

\stephead{Two edges with the same label.}
We show that two distinct edges of $K$ with the same label $e$
cannot have comparable upper nodes, where a node is comparable
with itself and with its ancestors and descendants.

Consider an edge with upper state $F$ and label $e=uv$. Its
candidate arises from an internal arc of $e$ in $W_F$. Thus
$W_F$ contains both $u^-$ and $v^-$ by normalization. One of
these inputs is the selected head in the group of $F$.
Suppose another edge with label $e$ has its upper state $G'$
at a strict descendant of $C(F)$. The state $G'$ also has both
inputs in $W_{G'}$. It supports the selected head at $C(F)$
with value
\[
           \sigma(G')-d_F=\delta+d_{G'}-d_F>\delta,
\]
a contradiction.

If the two upper nodes coincide, both upper states attain
$\delta$ at both selected heads. Each head chooses the first
attaining state, so the two upper states must be the same $F$.
A fixed orientation of $e$ produces only one candidate for $F$.
Thus the two edges must come from opposite orientations. In that
case $W_{F-e}$ contains both endpoint outputs by
Lemma~\ref{lem:moves}, applied to the two deletions. It also
contains both endpoint inputs. At depth $d_F$ the state $F-e$
is assigned to $C(F)$ by~\eqref{eq:colocate}. It gives value
$\sigma(F-e)-d_F=\delta+1$ at the selected heads, again a
contradiction. This proves the assertion.

\stephead{Bounding the number of delayed exceptions.}
We show that $K$ is a forest. Suppose it contains a cycle,
allowing a cycle of two parallel edges. Start at a vertex of the
cycle whose associated node has minimum depth on the cycle.
All other associated nodes are descendants of this node or the
node itself. Indeed consecutive vertices of the cycle correspond
to a parent and a child in $\forest$, and leaving the subtree
would require visiting a smaller depth. The first edge of the
cycle therefore has the starting node as its upper node.
Traversing an edge of $K$ changes exactly the membership of
its label in the current state. To return to the starting
state, we must use that first label again. The two upper nodes
would be comparable, contrary to the preceding assertion.
There are no loops since $F\ne F-e$. Thus $K$ has at most
$g-1$ edges.

\stephead{Completing the count.}
At most $n_0$ base candidates and at most $g-1$ delayed
candidates fail to contribute. Substituting this in
\eqref{eq:difference} and using~\eqref{eq:gatebudget}, we obtain
\[
 \Delta(S)-\Delta(R')
 \ \geq\ \sum_{F\in\mathcal G}c_F+g-n_0-(g-1)-n_-
 \ \geq\ 1.
\]
Since $M'$ is nonempty, $R'$ is a proper subset of $S$.
Induction gives $\Delta(S)>0$. Restoring the vertical arcs
can only increase the difference, completing the proof.
\end{proof}

\subsection{A branch that marks the chosen orientation}\label{sec:found}

\begin{lemma}\label{lem:failed}
If the test $\headtest(p,A,b^+)$ fails, the set $I$ it
returns satisfies $I\cap X_1\ne\emptyset$.
\end{lemma}
\begin{proof}
Suppose $I\cap X_1=\emptyset$, as in
Section~\ref{sec:placement}. Work with the fixed final forest
and with the exclusions $I$. Recall from Lemma~\ref{lem:cert}
that $Y$ is optimal under these exclusions. By~\eqref{eq:V}
and the properties following it, $Y$ contains all terminal
occurrences of $V$. If $Y\cap V$ is a proper subset of $V$,
then Lemma~\ref{lem:strict} gives
$d_{D_{\forest}}(Y\cap V)>d_{D_{\forest}}(V)$. By
\eqref{eq:uncross} we obtain
$d_{D_{\forest}}(Y\cup V)<d_{D_{\forest}}(Y)$.
But $Y\cup V$ respects all the exclusions, since both $Y$ and
$V$ do, and it contains all the pins of $Y$. This contradicts
optimality. Therefore $V\subseteq Y$. In particular $b^+$ occurs
at a root in $Y$, contrary to failure of the test under $A$.
\end{proof}

\begin{lemma}\label{lem:found}
If the current active node admits a completion of size at most
$m$, Algorithm~\ref{alg:solve} marks an orientation of a link
of a minimum completion.
\end{lemma}
\begin{proof}
Follow the local search for $y=(a,b)$ with $P=T\cap U$ and
the choices of $p,t$ from Section~\ref{sec:witness}. Initially
$Z=\{t^-\}$ is disjoint from $U$. Whenever $Z$ avoids $U$,
the tail test passes by Lemma~\ref{lem:tail}. If the head
test succeeds, the algorithm marks $y$. Otherwise,
Lemma~\ref{lem:failed} gives an output $w^+\in I\cap X_1$.
Since $I\subseteq A$, the algorithm chooses a representative
$(u_w,w)\prec y$. Lemma~\ref{lem:order} implies $u_w^+\notin U$,
irrespective of which representative was chosen. The child
excluding $u_w^+$ still has $Z\cap U=\emptyset$.

Thus every failed test along this branch has a child preserving
the desired property. The search has finite depth by
Lemmas~\ref{lem:local} and~\ref{lem:cert}. Hence it must mark
$y$ in some call. The underlying link $ab$ belongs to $S^\star$,
which is a minimum completion.
\end{proof}

\section{A counting argument using perfect matchings}\label{sec:matching}

It remains to bound the number of links marked by the algorithm.
Lemma~\ref{lem:found} is of use on a \YES-instance. For the
running time we need a bound on the number of marked links
also at a node with no completion within the budget. From this
section onwards, we assume only that the node is active.

Fix $p^+\in T^+$ and $t^-\in T^-$ with $p\ne t$. Consider a
marked orientation $(u,v)$ and any successful call for it with
this choice of $p,t$. For every earlier orientation $(u',v')$,
either $u'{}^+\notin M$ or $v'{}^+\in A$, by~\eqref{eq:earlier}.
The sets $M$ and $A$ may be different for each marked orientation.
We would like to use this observation without enumerating all
possible choices for the two sets.

We first give a counting lemma for two bipartite graphs. The
alternating path argument is also used for the directed problems
in~\cite{roy}. We include its proof. We will need some further
properties of matchings to construct the second bipartite graph.
None of the bipartite graphs in the counting argument has to
be constructed by the algorithm.

\subsection{Matchings with the same multiset of tags}\label{sec:tags}

We call the two vertex classes of a bipartite multigraph the
\emph{rows} and the \emph{columns}. An edge represents an
assignment of a row to a column. Each edge has a \emph{tag} from
a finite set. Edges can have the same tag, and we distinguish
parallel edges even when their tags are the same. A matching
uses particular edges. For a matching $P$, let $\tags(P)$ be
the multiset of tags of its edges. We fix an order on the tags
and represent each multiset by the vector of its multiplicities
in this order. The sum of multisets is obtained by adding their
multiplicities.

A \emph{square} is the bipartite graph induced by a set of rows
and a set of columns of the same cardinality. The size of the
square is the number of its rows.

\begin{defn}[Positive square and possible set]\label{def:positive}
A square is \emph{positive} if for some multiset $\mu$ the number
of its perfect matchings $P$ with $\tags(P)=\mu$ is odd. A set of
columns is \emph{possible} if there exists a positive square
whose column set is exactly this set. We define a possible set of
rows analogously.
\end{defn}

The empty square is positive. If every edge of a square has a
different tag, the square is positive exactly when it has a
perfect matching. The situation changes when we reuse tags.
For example, consider two rows $x,y$ and two columns each having
an edge tagged $a$ to $x$ and an edge tagged $b$ to $y$.
Both perfect matchings have multiset $\{a,b\}$. Hence the
square is not positive.

We say that two columns are \emph{copies} of the same type if
at every row their incident edges correspond bijectively with
equal tags. Thus a copy repeats all the tags of the original.
The two columns are distinct positions. Interchanging their
assignments in a perfect matching pairs it with a different
matching with the same multiset. Consequently two copies of the
same type cannot belong to a possible set. The same holds for
rows.

\begin{observation}\label{obs:subsets}
Every subset of a possible set is possible.
\end{observation}
\begin{proof}
Consider a positive square, and a multiset that occurs on an odd
number of its perfect matchings. Group these matchings according
to the particular edges assigned to the columns we want to
remove. Some group has odd size. Remove the specified edges
of this group and their endpoints. The remaining matchings in
the group have the same multiset of tags. Conversely, every
perfect matching of the remaining square with that multiset
extends by the specified edges to a matching of the group.
Thus the smaller square is positive. The proof for rows is
identical.
\end{proof}

The next observation will be important when different copies of
a graph use the same tags.

\begin{observation}\label{obs:product}
Given finitely many positive squares, choose a perfect matching
in each of them. Some total multiset of tags occurs for an odd
number of ordered tuples of these choices. Conversely, if one
square is not positive, every total multiset occurs for an even
number of tuples.
\end{observation}
\begin{proof}
For each square, choose the lexicographically first multiplicity
vector that occurs an odd number of times. Consider the sum of
these vectors. The tuples with exactly these individual vectors
are odd in number. Any other choice of individual vectors all
having odd counts gives a lexicographically larger sum. Indeed,
at the first coordinate where any vector changes, every changed
entry increases and no entry decreases. Finally, if some
individual vector has even count, the product of the counts is
even. Summing over all choices giving the specified sum proves
the first assertion. The same product argument proves the
converse.
\end{proof}

In particular, a disjoint union of positive squares is positive.
The assertion concerns the existence of a multiset with odd
count. The multiset obtained by taking an arbitrary witnessing
matching from each square need not have odd count in the union.
For example, take two disjoint squares of size one, each with
two parallel edges tagged $a$ and $b$. There are two ways to
obtain $\{a,b\}$ in the union, but only one way to obtain
$\{a,a\}$.

\subsection{Switching along an alternating path}\label{sec:switch}

Fix a set of rows. A \emph{full list} of columns has as many
positions as there are rows. It is positive if the square using
all the rows and these positions is positive. A position of a
specified type is a copy of that type. When comparing two lists
we may identify common positions, always of the same type, and
keep the remaining positions distinct. We use set notation on
these positions. For example, $B_1-x+y$ replaces the position
$x$ of $B_1$ by the position $y$. Reordering positions does
not affect any of the counts.

For full lists $B_1,B_2$ let $N_\mu(B_1,B_2)$ count ordered
pairs of perfect matchings on these lists, using all the rows
in each matching, whose two multisets add up to $\mu$.

\begin{lemma}\label{lem:switch}
For any two full lists $B_1,B_2$, any $x\in B_1\setminus B_2$
and any multiset $\mu$,
\begin{equation}\label{eq:switch}
 N_\mu(B_1,B_2)\ \equiv\
 \sum_{y\in B_2\setminus B_1}
      N_\mu(B_1-x+y,B_2-y+x)\pmod 2 .
\end{equation}
In particular, if $B_1,B_2$ are positive, there exists a position
$y\in B_2\setminus B_1$ for which both new lists are positive.
\end{lemma}
\begin{proof}
Take a pair of matchings counted on the left. Draw both matchings
together, identifying the rows and the common columns. Color the
edges of the first matching blue and those of the second red.
If an edge is used twice, retain both colored copies. Each row
and each common column has one edge of each color. All the
remaining positions have degree one.

Starting at $x$, follow the alternating path in this union. Its
other end is a column. Consequently the path has even length
and its last edge is red. The other end is a position
$y\in B_2\setminus B_1$. Interchange the colors along this
path. The resulting matchings are counted in the summand for
$y$. The switch preserves the total multiset, including the
multiplicities of tags on parallel edges.

It remains to consider all the pairs counted on the right.
Figure~\ref{fig:switch} shows the two cases. In the summand for $y$, start at $y$ and follow the alternating
path beginning with its blue edge. If the other end is $x$,
switching the colors gives the inverse of the operation above.
Otherwise the other end is some
$y'\in (B_2\setminus B_1)\setminus\{y\}$. Switching the path
gives a pair in the summand for $y'$. In that pair, the path
from $y'$ ends at $y$, so the same operation recovers the
original pair. The two pairs are distinct since their indices
are different. Thus all pairs of the second kind occur in pairs
of equal total multiset, proving~\eqref{eq:switch}.

If the two original lists are positive, choose $\mu$ with odd
count on the left by Observation~\ref{obs:product}. At least
one summand has odd count. Both lists in this summand are
positive by the converse part of that observation.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small]
\foreach \dx/\last/\which in {0/x/1,6.45/{y'}/2}{
 \begin{scope}[shift={(\dx,0)}]
   \node[port,draw=arcblue] (a) at (0,0) {$y$};
   \node[port] (b) at (1.22,1) {$r$};
   \node[port] (c) at (2.44,0) {$f$};
   \node[port] (d) at (3.66,1) {$r'$};
   \node[port,draw=linkred] (e) at (4.88,0) {$\last$};
   \draw[ordinary] (a)--(b) (c)--(d);
   \draw[special] (b)--(c) (d)--(e);
   \ifnum\which=1
     \node at (2.44,-.76) {(a) Return to the original lists};
   \else
     \node at (2.44,-.76) {(b) Pair two different summands};
   \fi
 \end{scope}
}
\end{tikzpicture}
\caption{The two possibilities in a summand of~\eqref{eq:switch}.
Solid and dashed edges belong to the first and second matching,
respectively. Here $r,r'$ are rows and $f$ is a common column.
The path may have any positive even length.}
\label{fig:switch}
\end{figure}

\subsection{An ordered list of pairs of columns}\label{sec:product}

We next state how we combine the two tests. In a bipartite graph
with a specified set of fixed columns, suppose that the number
of rows exceeds the number of fixed columns by $b\geq 1$. We
call $b$ its \emph{width}. A list of $b$ additional positions
is positive if it gives a positive full list together with the
fixed columns.

We allow $b$ distinct \emph{dummy types}. Each dummy type has
one edge to each row, with a fresh tag for every pair consisting
of a dummy type and a row. Copies of a dummy type retain those
tags. If a possible set of columns includes all the fixed
columns, we can complete it to a positive full list using
distinct unused dummy types. Indeed, take a positive square
for the set and assign the new dummy columns bijectively to
the unused rows. The fresh tags prescribe these assignments.
The number of matchings for the enlarged multiset is exactly
the old odd count. Conversely, deleting the dummy positions
from a positive full list gives a possible set by
Observation~\ref{obs:subsets}. In the applications we add the
dummy types after choosing the possible set.

\begin{lemma}\label{lem:product}
For $j\in\{1,2\}$, let a tagged bipartite graph have fixed
columns and width $b_j$. Let $Q_j$ be a list of $b_j$ distinct
dummy types that is positive together with its fixed columns.
Suppose that we are given an ordered list of pairs of column
types $(x_{i,1},x_{i,2})$, $i\in[r]$. For every $i$ and
$j$ let $D_{i,j}$ be a list of $b_j-1$ additional positions
in graph $j$. Assume the following.
\begin{enumerate}
\item For every $i\in[r]$ both $D_{i,1}+x_{i,1}$ and
$D_{i,2}+x_{i,2}$ are positive.
\item For every $i'\!<i$, at least one of $D_{i,1}+x_{i',1}$
and $D_{i,2}+x_{i',2}$ is not positive.
\end{enumerate}
Then $r\leq b_1 b_2$.
\end{lemma}
\begin{proof}
For each permutation $\pi$ of $[r]$, consider the following
tuples of matchings. For every $i\in[r]$ and $j\in\{1,2\}$
take a pair of perfect matchings, the first on the list
$D_{i,j}+x_{\pi(i),j}$ and the second on $Q_j$, in both cases
including the fixed columns of graph $j$. We count tuples
together with their permutation, grouping them by the total
multiset of tags. We may distinguish tags of different graphs
by including $j$ in each tag.

For the identity permutation all the lists are positive.
By Observation~\ref{obs:product}, some total multiset $\mu$
has odd count for this permutation. Every nonidentity permutation
has an $i$ with $\pi(i)<i$. For this $i$ at least one first
list is not positive, so the count for $\mu$ is even. Hence
the total number of tuples with multiset $\mu$ over all
permutations is odd.

Write $Q_j=(q_{j,1},\ldots,q_{j,b_j})$. Apply
Lemma~\ref{lem:switch} to each pair, with the fixed columns
identified and all other positions kept separate. We start
from the position $x_{\pi(i),j}$. By the lemma, we may replace
the pair of lists by a choice of $\ell_{i,j}\in[b_j]$ and
the two lists
\begin{equation}\label{eq:switched}
 D_{i,j}+q_{j,\ell_{i,j}}
 \qquad\text{and}\qquad
 (Q_j-q_{j,\ell_{i,j}})+x_{\pi(i),j}.
\end{equation}
This preserves parity for each total multiset. To see this,
hold all the other matchings fixed and apply~\eqref{eq:switch}
to the remaining multiset required from this pair. Summing
over the other matchings and repeating for the successive
pairs gives the assertion. In particular a dummy position in
$D_{i,j}$ and a position of the same type in $Q_j$ are kept
distinct during the switch.

Suppose $r>b_1b_2$. In each resulting tuple choose the
lexicographically first pair $i<i'$ with
$(\ell_{i,1},\ell_{i,2})=(\ell_{i',1},\ell_{i',2})$.
Interchange $\pi(i)$ and $\pi(i')$. For both $j=1,2$,
interchange the second matchings in~\eqref{eq:switched} at
$i$ and $i'$, identifying the corresponding positions.
This is valid because the omitted dummy is the same. The
first lists in~\eqref{eq:switched} do not use the permutation,
so we leave their matchings unchanged. The total multiset is
unchanged.

The chosen pair of indices depends only on the dummy indices,
which did not change. Repeating the operation therefore gives
back the original tuple. It has no fixed point since the
permutation changes, even if the corresponding types agree.
This pairs up all tuples with multiset $\mu$, contradicting
the odd count. Thus $r\leq b_1b_2$.
\end{proof}
\FloatBarrier

\section{Extending a possible set of columns}\label{sec:redundant}

To apply Lemma~\ref{lem:product}, we need one fixed graph for
the tails and one fixed graph for the heads. The main difficulty
is that the head test constructs different forests for different
sets of earlier heads. We will use several copies of a single
graph. In this section we prove the matching properties that
will allow us to pass from one copy to another. Throughout this
section we consider arbitrary squares, without a requirement to
include any fixed columns.

\subsection{Extension and redundant columns}\label{sec:extension}

For a family $\mathcal C$ of column positions on a given set of
rows, let $\nu(\mathcal C)$ be the maximum size of a possible
subset of $\mathcal C$. Equivalently, it is the maximum size of a
positive square in this graph. In particular the maximum for
the rows has the same value.

\begin{lemma}\label{lem:extend}
Every possible subset of $\mathcal C$ is contained in a possible
subset of $\mathcal C$ of size $\nu(\mathcal C)$. The analogous
statement holds for rows.
\end{lemma}
\begin{proof}
Call the columns of $\mathcal C$ the original columns. For each
row introduce a new column with a single edge to that row.
We call this column its lock. Every possible subset of
$\mathcal C$ extends to a positive full list by taking the locks
of the unused rows of a witnessing square. Each of the added
assignments is forced. Conversely, the original columns in
a positive full list are possible by Observation~\ref{obs:subsets}.

Fix a possible subset $I$ of $\mathcal C$. Choose a positive
full list $B_2$ with as many original columns as possible.
It contains $\nu(\mathcal C)$ original columns. Among positive
full lists containing $I$, choose $B_1$ with the largest number
of original columns and, subject to this, with the largest
number of locks in common with $B_2$. Here the two lists use
positions from the same family of original columns and locks.
We identify all the positions they have in common.

If $B_1$ has fewer original columns than $B_2$, there is a
lock $x\in B_1\setminus B_2$. By Lemma~\ref{lem:switch}, we
can replace $x$ in $B_1$ by some $y\in B_2\setminus B_1$ and
keep the list positive. We have retained $I$. If $y$ is an
original column, the number of original columns has increased.
If $y$ is a lock, the number of common locks has increased.
Both contradict the choice of $B_1$. Thus $B_1$ has the
required number of original columns. Interchanging the two
classes of the bipartite graph proves the assertion for rows.
\end{proof}

\begin{defn}[Redundant column]\label{def:redundant}
A new column $c$ is \emph{redundant} for $\mathcal C$ if
$\nu(\mathcal C+c)=\nu(\mathcal C)$.
\end{defn}
By Observation~\ref{obs:subsets}, adjoining a single column
increases the maximum by at most one. In particular, a fresh
copy of a column already present is redundant. Indeed, a
positive square cannot use both copies, and one copy can
replace the other.

\begin{lemma}\label{lem:persist}
Suppose that $\mathcal C\subseteq\mathcal D$ on the same row
set. If $c$ is redundant for $\mathcal C$, then $c$ is redundant
for $\mathcal D$. Consequently, if each member of a family
$\mathcal E$ is redundant for $\mathcal C$, then
$\nu(\mathcal C\cup\mathcal E)=\nu(\mathcal C)$. For any further
column $x$, redundancy for $\mathcal C$ is equivalent to
redundancy for $\mathcal C\cup\mathcal E$.
\end{lemma}
\begin{proof}
Let $I$ be a maximum possible subset of $\mathcal C$. Extend
it to a maximum possible subset $I'$ of $\mathcal D$ by
Lemma~\ref{lem:extend}. If adding $c$ to $\mathcal D$ increased
the maximum, $I'$ could be extended in $\mathcal D+c$.
The only possible extension by one position is $I'+c$, by
maximality in $\mathcal D$. Hence $I+c$ would be possible,
contradicting redundancy for $\mathcal C$.

For the second assertion, add the members of $\mathcal E$
one at a time and use the first assertion. Finally, if $x$
is redundant for $\mathcal C\cup\mathcal E$, then
\[
 \nu(\mathcal C)\leq\nu(\mathcal C+x)
 \leq \nu(\mathcal C\cup\mathcal E+x)
 =\nu(\mathcal C\cup\mathcal E)=\nu(\mathcal C).
\]
The other implication follows from the first assertion.
\end{proof}

We can also add any number of rows isolated from the columns
under consideration, including the column being tested. Such
rows do not affect any of the possible sets of columns. Thus
we may first prove redundancy for a subfamily on all its
neighbors and then use Lemma~\ref{lem:persist} in a larger
graph.

Fix a tag denoted by $0$, called the \emph{neutral tag}. A
\emph{singleton} $\sng{x}$ has just one edge, to row $x$,
with tag $0$. For distinct rows $x,y$, a \emph{pair column}
$\two{x}{y}$ has exactly two edges, to $x$ and $y$, both
with tag $0$. We always use new positions when we adjoin
such columns.

\subsection{Forcing a singleton using a bounded number of columns}
\label{sec:testcolumns}

We will need to establish the redundancy of many singletons.
We first show how a small set of additional columns can do this
when we already have a large possible set.

\begin{lemma}\label{lem:slots}
Let $\mathcal B$ consist of $b$ jointly possible columns and
let $D$ be a set of rows. Suppose
$|\neigh(\mathcal B)\cup D|\leq b+\ell$, where
$\neigh(\mathcal B)$ consists of all neighbors of the columns
of $\mathcal B$. Add $\ell$ new columns, called test columns,
each having neighborhood exactly $D$ and one edge to each row
in $D$. Use a distinct fresh tag on each of these edges.
Then, for every $x\in D$, the singleton $\sng{x}$ is redundant
for the resulting family.
\end{lemma}
\begin{proof}
Let $\mathcal C$ consist of $\mathcal B$ and the $\ell$ test
columns. Suppose $\sng{x}$ increases the maximum. Since the
columns of $\mathcal C+\sng{x}$ together have at most $b+\ell$
neighbors, $\nu(\mathcal C)\leq b+\ell-1$. By
Lemma~\ref{lem:extend}, there is a maximum possible subset
$I$ of $\mathcal C$ containing $\mathcal B$. At least one
test column $c$ is outside $I$. Applying Lemma~\ref{lem:extend}
to $I$ after adding the singleton, we find that $I+\sng{x}$
is possible, since no other column can extend $I$.

In a positive square for $I+\sng{x}$, replace $\sng{x}$ by
$c$. Take a multiset occurring an odd number of times in the
old square. Remove one neutral tag from it and add the tag
of the edge of $c$ to $x$. Any matching with the resulting
multiset must use this edge, since its tag is fresh. Replacing
that edge by the singleton edge gives a bijection with the
old matchings of the specified multiset. Thus $I+c$ is
possible, contradicting maximality of $I$.
\end{proof}

\subsection{Comparing two copies}\label{sec:twocopies}

Consider two copies of a graph that have some rows in common.
The following lemma applies to a chosen subfamily of columns.
Other columns of the eventual graph need not occur in pairs.

To see the role of the tags, consider two private rows $x,y$ and
one common row $z$. The first column has edges to $x,z$ tagged
$a,b$, respectively. Its copy has edges to $y,z$ with the same
respective tags. Add the pair column $\two{x}{y}$. There are
two perfect matchings on the three rows, both with multiset
$\{a,b,0\}$. Changing just one of the two tags $b$ to a fresh
tag would give a positive square of size three. We will need
the two edges to have the same tag.

\begin{lemma}\label{lem:mirror}
For $i\in\{1,2\}$, let $\mathcal C_i$ consist of $q$ columns
having neighbors only in a set $R_i$ of $q$ private rows and
a set $R_0$ of common rows. The three row sets are disjoint
and the column sets are disjoint. Suppose that the two graphs
are copies under bijections of the private rows and of the
columns which fix every common row and preserve all edge tags
and multiplicities. Suppose also that each square on
$R_i,\mathcal C_i$ is positive. Then for each pair $x,y$ of
corresponding private rows the column $\two{x}{y}$ is redundant
for $\mathcal C_1\cup\mathcal C_2$.
\end{lemma}
\begin{proof}
The square on all $2q$ private rows and the $2q$ columns is
positive by Observation~\ref{obs:product}. Hence the maximum
is $2q$. If the pair column increased this value, then, after
adding it, we could extend the possible set of all the private
rows to a possible set of $2q+1$ rows by Lemma~\ref{lem:extend}.
It would consist of the private rows and one common row. A
witnessing positive square would use all $2q+1$ columns.

Interchange the copies in every perfect matching of this
square. Fix the common row and the pair column. All edges have
corresponding edges with the same tags. Moreover, the row
assigned to the pair column changes from $x$ to $y$ or from
$y$ to $x$. Thus we have an operation that preserves the
multiset of tags, changes the matching and is its own inverse.
Every multiset has an even count, contradicting positivity.
\end{proof}

\subsection{Moving one edge of a column}\label{sec:move}

The next lemma explains the use of the pair column. In a copy
of a column, we want to change the endpoint of one particular
edge while keeping all its other edges. This will allow us to
use rows in the copy for the parent of a node, even when the
column comes from the copy for the child.

\begin{lemma}\label{lem:move}
Suppose $\two{x}{y}$ is redundant for $\mathcal C$. Let $c$ be
a column of $\mathcal C$ or a column redundant for $\mathcal C$.
In a fresh copy of $c$, move one specified edge from row $x$
to row $y$ without changing its tag. The resulting column $c'$
is redundant for $\mathcal C$.
\end{lemma}
\begin{proof}
Let $a$ be the tag of the specified edge, and let $q=\nu(\mathcal C)$.
If $c'$ increased the maximum, there would be a positive square
using $q$ columns of $\mathcal C$, the new column and $q+1$ rows.
Fix any such choice of old columns and rows. For a multiset $\mu$,
let $n_1,n_2,n_3$ count the perfect matchings with multiset $\mu$
for the following three choices of the last column, in the order
shown in Figure~\ref{fig:move}.
\begin{enumerate}
\item a fresh copy of $c$,
\item $c'$, and
\item a column with one edge to $x$ and one to $y$, both tagged $a$.
\end{enumerate}

We show that $n_1+n_2+n_3$ is even. Matchings using an unchanged
edge of the last column correspond in the first two squares.
A matching using the specified edge at $x$ in the first square
corresponds to the matching using the edge at $x$ in the third
square. Similarly, a matching using the moved edge at $y$ in
the second square corresponds to one using the edge at $y$
in the third square. We keep every other assignment unchanged.
These correspondences pair all the matchings under consideration,
including when other parallel edges have tag $a$.

The first count is even by the assumption on $c$ and the
redundancy of a copy of a column already present. The third
count is even by redundancy of $\two{x}{y}$. Indeed, changing
the tag on both edges of this pair column from $0$ to $a$
replaces one occurrence of $0$ by one occurrence of $a$ in
every matching, independently of the chosen row. For a multiset
without the required tag the count is zero. Thus $n_2$ is
even for every $\mu$. This rules out the positive square and
proves the lemma.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \x/\j in {0/1,4.35/2,8.7/3}{
 \begin{scope}[shift={(\x,0)}]
  \node[port] (z) at (0,1) {$w$};
  \node[port] (x) at (0,0) {$x$};
  \node[port] (y) at (0,-1) {$y$};
  \node[draw=navyink,fill=layerfill,minimum size=7mm] (q) at (2.3,0) {$\j$};
  \ifnum\j<3
    \draw[ordinary] (z)--node[above,sloped] {$b$}(q);
  \fi
  \ifnum\j=1
    \draw[special] (x)--node[below] {$a$}(q);
  \fi
  \ifnum\j=2
    \draw[special] (y)--node[below,sloped] {$a$}(q);
  \fi
  \ifnum\j=3
    \draw[special] (x)--node[above] {$a$}(q);
    \draw[special] (y)--node[below,sloped] {$a$}(q);
  \fi
 \end{scope}
}
\end{tikzpicture}
\caption{The three choices for the last column in
Lemma~\ref{lem:move}. One unchanged edge is shown. Assignments
using that edge correspond in the first and second squares.
Each dashed assignment has a partner with the same row and tag
in exactly one of the other two squares.}
\label{fig:move}
\end{figure}

We emphasize that the family $\mathcal C$ remains unchanged
when applying Lemma~\ref{lem:move}. After the first move we
may use the resulting redundant column as $c$ in the next
application. Once all the required columns have been obtained,
we may adjoin them together by Lemma~\ref{lem:persist}.
\FloatBarrier

\section{The bipartite graph for the tails}\label{sec:left}

We now construct the first graph in Lemma~\ref{lem:product}.
Recall that we have fixed $p^+,t^-$ at an active node. The graph
will be the same for every orientation, every choice of $P$ and
every local exclusion set $Z$ for these two ports. We begin by
describing how to represent a collection of arc-disjoint paths
by a matching. We use the same representation for the heads.

\subsection{Representing paths by matchings}\label{sec:routing}

Ingleton and Piff~\cite{ip} used a correspondence between
vertex-disjoint paths and matchings. Here we need arc-disjoint
paths, so we give each arc its own row and column.

Let $D$ be a digraph whose capacities have been expanded into
unit arcs. We index both the row and the column of an arc $f$
by $f$. In addition, we may place any number of distinct \emph{start
rows} at specified vertices. The \emph{incoming positions} at
a vertex $v$ are the rows of arcs ending at $v$ and the start
rows placed at $v$. If the arc $f$ starts at $v$, its column
can be assigned either its own row or any incoming position
at $v$. We call these a \emph{self assignment} and a
\emph{transition}, respectively. We may also add demand columns
at vertices. A demand column at $v$ can use an incoming position
at $v$.

Suppose a path starts at the vertex of a start row $g$,
uses the arcs $f_1,\ldots,f_j$ in this order and ends at the
vertex of a demand column $c$. Assign $g$ to the column for
$f_1$, the row for $f_i$ to the column for $f_{i+1}$ for
$i\in[j-1]$, and the row for $f_j$ to $c$. If the path has
length zero, assign $g$ directly to $c$. For a collection
of arc-disjoint paths using distinct starts and demands, these
assignments form a matching. Assign all unused arc columns
their own rows. Figure~\ref{fig:path} shows the assignments
for a path with three arcs.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \x/\name/\lab in {0/u/u,2.55/v/v,5.1/w/w,7.65/s/s}{
 \node[port] (\name) at (\x,2.15) {$\lab$};
}
\draw[direct] (u)--node[above] {$f_1$} (v);
\draw[direct] (v)--node[above] {$f_2$} (w);
\draw[direct] (w)--node[above] {$f_3$} (s);
\node[anchor=east] at (-.8,.83) {Rows};
\node[anchor=east] at (-.8,-.44) {Columns};
\foreach \x/\i/\r/\c in {0/0/g/{f_1},2.55/1/{f_1}/{f_2},5.1/2/{f_2}/{f_3},7.65/3/{f_3}/c}{
 \node[port] (r\i) at (\x,.83) {$\r$};
 \node[draw=navyink,fill=layerfill,minimum size=7mm] (c\i) at (\x,-.44) {$\c$};
 \draw[ordinary] (r\i)--(c\i);
}
\foreach \i/\j in {1/0,2/1,3/2}{
 \draw[gray,densely dotted,thick] (r\i)--(c\j);
}
\end{tikzpicture}
\caption{The start row $g$ is at $u$ and the demand column $c$
is at $s$. The solid edges in the bipartite graph give the
matching for the path. Dotted edges indicate the unused self
assignments.}
\label{fig:path}
\end{figure}

Conversely, suppose a matching covers every arc column and the
specified demand columns. Trace backwards from each demand.
If its assigned row is an arc row $f$, continue from the column
of $f$ to its assigned row. Each arc row is assigned at most
once. In particular, a trace cannot first enter a cycle, since
the row at the entry would be used both on the cycle and by
the assignment leading to it. Similarly, two traces cannot
meet. Thus every trace ends at a distinct start row. Reversing
the traces gives arc-disjoint walks to the demands, from which
we can delete cycles to obtain arc-disjoint paths. Other columns
in the matching may use rows, but cannot give an additional
starting point to any of these traces.

\subsection{Removing the first units of cut value}\label{sec:leftgraph}

Since $B$ is $\beta$-feasible and $p\ne t$, we can fix an
integral flow of value $\beta$ from $p^+$ to $t^-$ in $B$.
Let $K$ be its residual digraph. If $\beta=0$, use the zero
flow. By~\eqref{eq:residual}, for every set $X$ containing
$p^+$ and omitting $t^-$, we have $d_K(X)=d_B(X)-\beta$.
We use this same $K$ in the entire first graph.

Apply the construction of Section~\ref{sec:routing} to $K$,
placing $k$ start rows at each port of $T$. The arc columns
are the fixed columns. This gives width $b_1=k\tau$.
We include the following additional column types.
\begin{enumerate}
\item For each output $u^+$, include a demand type $x(u^+)$
at $u^+$. This is the type for the tail of $(u,v)$ for every $v$.
\item For each unit arc $f$ of $K$, include a separate demand
type $a_f$ at the head of $f$. In particular, two arcs with
the same head still give different types.
\item For each start row, include a lock having only this row
as its neighbor.
\end{enumerate}
Use a distinct tag for every edge of the graph on these distinct
types and the fixed columns. Any subsequent copy of a type
repeats its tags. Include $b_1$ dummy types as in
Section~\ref{sec:product}. The dummy list is positive with
the fixed columns, since we may take all self assignments and
use the dummies on the start rows.

\begin{lemma}\label{lem:left}
Consider a local call for $(u,v)$ with the fixed $p,t$ in which
the tail test passes, and let $M$ be its least minimizer.
There is a list $D_1$ of $b_1-1$ additional positions such that
$D_1+x(u^+)$ is positive, and $D_1+x(w^+)$ is not positive
for every output $w^+\notin M$.
\end{lemma}
\begin{proof}
Let $J_M$ be the set of unit arcs of $K$ leaving $M$, and
let $j=|J_M|$. Since the test passes, $u^+\in M$ and
\[
                  j=d_B(M)-\beta\leq h-\beta\leq m-1\leq k-1.
\]
Lock all $k$ start rows at each port of $T\setminus P$.
For each $f\in J_M$ take the demand type $a_f$ at its head.
We first show that the fixed columns, these locks, the $j$
demands and $x(u^+)$ are jointly possible.

\stephead{Routing to the tails of the exiting arcs.}
In $K[M]$, place a source arc of capacity $k$ to every member
of $P$. For each $f\in J_M$, put a unit arc to a new sink
from the tail of $f$. Put one more unit arc from $u^+$ to the
sink. Consider a cut with $X\subseteq M$ on the source side
besides the source. If $X$ misses a port of $P$, its cost is at
least $k\geq j+1$. Otherwise its cost is
\[
 d_{K[M]}(X)+|\{f\in J_M\mid\text{the tail of }f\text{ is in }X\}|
                 +\ind[u^+\in X]=d_K(X)+\ind[u^+\in X].
\]
For $X=M$ this is $j+1$. For $X\subsetneq M$ containing $P$,
the set $X$ avoids $Z$. Since $M$ is the least minimizer,
$d_B(X)>d_B(M)$. Both sets contain $p^+$ and omit $t^-$, so
$d_K(X)>d_K(M)=j$. This proves the required cut bound in
all cases.

An integral flow of value $j+1$ now gives arc-disjoint paths
from distinct unlocked starts, one to each required tail and one
to $u^+$. Append $f$ to the path reaching the tail specified for
$f$. These appended arcs are distinct and were not used inside
$M$. This routes to the $j$ demand columns and $x(u^+)$.
Use Section~\ref{sec:routing} to obtain a matching, including
the locks. Every position used has a distinct type. The tags
therefore determine every matching edge in the resulting
square, so it is positive.

There are $k(\tau-|P|)+j$ locks and auxiliary demands in all.
This is at most $b_1-1$ since $|P|\geq 1$ and $j\leq k-1$.
Append distinct dummies to these positions to obtain $D_1$
of length $b_1-1$. The preceding positive square extends to
a positive full list with $x(u^+)$ by the dummy construction.

\stephead{Excluding every output outside $M$.}
Suppose $w^+\notin M$ and a perfect matching exists for
$D_1+x(w^+)$ with the fixed columns. Trace back from the
$j$ auxiliary demands and $x(w^+)$. All their starting rows
are unlocked, so they are at ports of $P\subseteq M$.
All $j+1$ destinations are outside $M$. Thus the traces use
at least $j+1$ distinct unit arcs leaving $M$. This contradicts
$|J_M|=j$. In particular this list is not positive.
\end{proof}
\FloatBarrier

\section{The bipartite graph for the heads}\label{sec:heads}

In this section we construct the second graph for
Lemma~\ref{lem:product}. Recall that the test for the head
constructs a forest and minimizes a cut on it. For a successful
call with forbidden set $A$ and tested output $z$, the least
minimizer $Y$ contains $z$ at a root and avoids $A$ at every
root. Our aim is to find a list of additional columns that can
be completed by the type for $z$ and cannot be completed by any
of the types for outputs in $A$.

It will be convenient to construct the graph first with the
roles of rows and columns interchanged. We will have private
rows and a row for each output. After interchanging the two
classes, the private rows become the fixed columns and the output
rows become the additional types. We must ensure that the number
of columns in excess of the private rows depends only on $k$.
We first explain why it is useful to have several copies of the
same graph.

\subsection{A digraph with one copy per level}\label{sec:template}

Take the digraph of Section~\ref{sec:forest} on a chain of
length $m$ and reverse all its arcs, retaining their capacities.
Do not include the arcs for the pins or the exclusions. Denote
the resulting digraph by $D_{\rm ch}$. More explicitly, we construct $D_{\rm ch}$
as follows.
\begin{enumerate}
\item Within level $i\in[m]$ we have a copy of $\rev{B}$,
the digraph obtained by reversing every arc of $B$.
\item For $i<m$ and $(u,v)\in\Oset$ we have a unit arc
from $v^-$ at level $i$ to $u^+$ at level $i+1$.
\item For $i<m$ and $x\in\allout$ we have an arc of capacity
$\Gamma$ from $x$ at level $i$ to $x$ at level $i+1$.
\end{enumerate}
We expand all capacities into unit arcs. Every unit arc has
its own identity, specifying its kind, the corresponding
arc and unit, and the level of its head. In particular, two
parallel units have distinct identities. We call the subgraph
on the first $d$ levels the \emph{prefix of length $d$}.
No arc enters a prefix from a later level.

Place $\beta$ numbered start rows at $p^-$ at each level. For
each output $x\in\allout$, we also provide a row $\xi_x$ at
$x$ at level one, called its \emph{output row}. An incoming
position at a port in a level is an arc ending there, one of
the numbered starts there, or its output row when present.
We sometimes restrict the set of output rows, in which case
we retain only the corresponding incidences.

There will be one copy of the bipartite graph constructed
from $D_{\rm ch}$ for each $r\in T^+\setminus\{p^+\}$.
Here and in the rest of the counting argument, $r$ denotes
a port, already an output. We call it the \emph{anchor} of
the copy. Since $B$ is $\beta$-feasible, there are $\beta$
arc-disjoint paths from $p^-$ to $r$ in $\rev{B}$. Indeed,
reverse a flow of value $\beta$ from $r$ to $p^-$ in $B$.
Fix these paths once for each $r$, and use them within every
level. Number the paths to correspond to the $\beta$ starts.
Their last arcs are distinct. We call these last arcs the
\emph{pivots for $r$} at that level. The paths have positive
length since $r$ and $p^-$ are distinct. For $\beta=0$ all
the sets of paths and pivots are empty.

\subsection{The columns in a copy}\label{sec:columns}

The private rows of copy $r$ consist of one row for each unit
arc of $D_{\rm ch}$ and each numbered start. We denote by
$[r,g]$ the private row in copy $r$ corresponding to a position
$g$. There is only one row $\xi_x$ for an output
$x$ at level one. This row is common to \emph{all} the copies.

We first introduce two kinds of columns in copy $r$.
\begin{enumerate}
\item For every arc $f$ introduce a column $c_{r,f}$.
It has an edge with the neutral tag to $[r,f]$. For each
incoming position $g$ at the tail of $f$, it also has an edge
to $[r,g]$ if $g$ is private, or to the common row $\xi_x$
if $g=\xi_x$. The tag of this edge is the ordered pair $(g,f)$.
\item For each pivot $f$ for $r$ include the singleton
$\sng{[r,f]}$ at its private row.
\end{enumerate}
The tag $(g,f)$ includes both position identities in the chain,
but \emph{does not include} the choice of the copy $r$. Thus
a particular transition has the same tag in different copies.
Within a copy every transition has a different tag, and these
tags are different from the neutral tag.

\begin{lemma}\label{lem:private}
In each copy, the arc columns and the pivot singletons together
with all its private rows form a positive square. The same holds
in each prefix if we take the arc columns ending in the prefix
and, in place of the original pivot singletons there, take the
pivot singletons of any one anchor in the same copy.
\end{lemma}
\begin{proof}
Fix an anchor $s$ whose pivots we use and a prefix of length $d$.
There are as many arc columns as arc rows, and there are
$\beta d$ pivot singletons and $\beta d$ starts. Use the
prescribed paths for $s$ in each of the first $d$ levels.
Route each numbered start along its path as in
Section~\ref{sec:routing}, assigning the last row to its pivot
singleton. Assign all unused arc columns their own rows.
The paths are arc-disjoint in each level and paths in different
levels use different arcs. This gives a perfect matching.

The multiset of the matching determines all the transitions,
since their tags are distinct in this copy. The singleton columns
have forced assignments and the remaining arc columns must use
their own rows. Hence this multiset occurs exactly once. Taking
the full chain and $s$ equal to the anchor of the copy proves
the first assertion as well.
\end{proof}

In particular, the set of all private rows of all copies is
possible. When we restrict to these rows and the columns above,
the squares in the copies are disjoint. Observation~\ref{obs:product}
applies even though they use common tags.

\stephead{The test columns.}
We now add the columns that account for the width. For each
copy $r$, each $w\in T$ and each $d\in[m]$, let
$D(r,w,d)$ be the union of the following sets of rows in
copy $r$. We include common output rows whenever they occur.
\begin{enumerate}
\item the incoming positions at $r$ in all levels $1,\ldots,d$,
\item the incoming positions at $w$ in level $d$.
\end{enumerate}
We take a set union, so a row occurring in both sets is included
only once. Add $J+1$ test columns for $(r,w,d)$, each with
neighborhood \emph{exactly} $D(r,w,d)$ and one edge to each
such row. Assign a fresh tag to each incidence of a test column.
This tag specifies the copy, the test column and the row.
When a row is later copied as a column type after transposition,
its copy inherits these tags as well.

This completes the construction before the dummy types are
added. Denote the family of columns by $\mathcal C$. If $H$
is a set of outputs, let $\mathcal C[H]$ denote these columns
restricted to all private rows and the common rows
$\{\xi_x\mid x\in H\}$. In particular, restriction removes all
incidences to the missing rows. The family of tests is fixed
independently of $H$. We write $\nu(\mathcal C[H])$ for the
maximum size of a positive square in this restriction.

The number of arc columns and pivot singletons is exactly the
number of private rows by Lemma~\ref{lem:private}. Hence the
width after transposition is the number of test columns. We obtain
\begin{equation}\label{eq:b2}
 b_2=m(|T^+|-1)\tau(J+1)\leq m\tau^2(J+1).
\end{equation}
At our active node with a fixed eligible $p,t$, this number
is positive. The purpose of the pivot singletons is to allow
us to use only $J+1$ test columns per choice of $r,w,d$ even
when $\beta$ is large.

\subsection{What a path of the final forest gives us}\label{sec:path}

Fix an arbitrary successful call $\headtest(p,A,z)$ and its
final forest $\forest$ and least minimizer $Y$. We do not use
any of the states of Section~\ref{sec:states}. Throughout the
rest of this section and until we transpose the graph, work
with $\mathcal C[A\cup\{z\}]$. In this graph the only common
rows are the rows of the earlier heads in $A$ and the one
row $\xi_z$. Since the test succeeds, $z\notin A$ and exactly
one root contains $z$, by Lemma~\ref{lem:merge}. Every root
excludes $A$ and every node excludes $p^-$.

Take a node $C$ at depth $d$ and let $C_1,\ldots,C_d=C$ be
the path to it from its root. Put
\[
 U_C=\{(i,x)\mid i\in[d],\ x\in Y_{C_i}\}
       \ \subseteq\ V(D_{\rm ch}).
\]
Thus the $i$th level contains just the ports from $Y_{C_i}$.
We call an arc \emph{internal} to $U_C$ if both its endpoints
are in $U_C$, and \emph{entering} if its tail is outside
$U_C$ and its head is inside.

\begin{lemma}\label{lem:pathcost}
At most $\beta d+J$ unit arcs of $D_{\rm ch}$ enter $U_C$.
\end{lemma}
\begin{proof}
Reverse the arcs on the path of the forest. Every arc entering
$U_C$ corresponds to a forward arc leaving $Y$ with tail at
one of $C_1,\ldots,C_d$, and conversely. Indeed, every forward
arc from a node of this path ends at the same node or its parent.
The reversal uses only the first $d$ levels and no later level
has an arc into the prefix. Thus the required number is exactly
the sum of the costs at the $d$ nodes. If $\forest$ has $N$
nodes, its total cost is at most $\beta N+J$ by
Lemma~\ref{lem:merge}. Each of the other $N-d$ nodes contributes
at least $\beta$. Subtracting gives the bound.
\end{proof}

\begin{lemma}\label{lem:observe}
Let $C$ have depth $d$, let $r\in (T^+\setminus\{p^+\})\cap Y_C$
and let $w\in T\cap Y_C$. For every row $x$ of $D(r,w,d)$
present in $\mathcal C[A\cup\{z\}]$, the singleton $\sng{x}$
is redundant for this family.
\end{lemma}
\begin{proof}
By~\eqref{eq:vertical}, $r$ belongs to $Y_{C_i}$ at every node
of the path. In copy $r$, take the columns of all arcs internal
to $U_C$ and the $\beta d$ pivot singletons for $r$ in the
prefix. Let $\mathcal B$ be this set of columns.

\stephead{Showing that $\mathcal B$ is possible.}
Consider a prescribed path to $r$ in level $i\leq d$. It
starts at $p^-$ outside $U_C$ and ends inside $U_C$. Take
the last arc of the path entering $U_C$ and the suffix after
that arc. All arcs of the suffix are internal. Start at the
row of this last entering arc, route along the suffix and
assign the final row to the pivot singleton. If the entering
arc itself is the pivot, assign its row directly to the
singleton. See Figure~\ref{fig:suffix}.

The $\beta d$ chosen entering arcs are distinct and the suffixes
are arc-disjoint. Take the rows of these entering arcs and the
rows of all internal arcs. The assignments just made, together
with self assignments on the unused internal arcs, give a perfect
matching on these rows and $\mathcal B$. Within this copy each
transition tag occurs on only one edge. The singleton assignments
are forced, so the multiset of this matching occurs once.
This proves that $\mathcal B$ is possible.

\stephead{Counting all neighbors.}
Let $a$ be the number of internal arcs. We have
$|\mathcal B|=a+\beta d$. Every row adjacent to a column of
$\mathcal B$ is an incoming position at a port of $U_C$.
For an internal arc column this holds both for its own row
and for each predecessor at its tail. For a singleton it
holds because its pivot ends at $r$. It also holds for the
rows of $D(r,w,d)$, since $r$ is present throughout the path
and $w$ is present at depth $d$.

Every incoming arc at these ports is either internal or entering.
There is no numbered start at these ports, since $p^-$ is absent
throughout. At level one the root avoids $A$, so among the common
rows only $\xi_z$ can occur. Thus by Lemma~\ref{lem:pathcost},
counting the rows that remain in our restriction, we have
\[
 |\neigh(\mathcal B)\cup D(r,w,d)|
 \ \leq\ a+\beta d+J+1=|\mathcal B|+(J+1).
\]
Here $D(r,w,d)$ on the left is restricted to the present rows.
The $J+1$ test columns for $(r,w,d)$ have exactly this restricted
set $D(r,w,d)$ as their neighborhood. Lemma~\ref{lem:slots}
gives redundancy of all the required singletons for $\mathcal B$
and these test columns. Lemma~\ref{lem:persist} gives the
assertion for the entire family.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\draw[rounded corners=6pt,draw=arcblue!60,fill=layerfill]
    (1.02,-.54) rectangle (3.48,.54);
\draw[rounded corners=6pt,draw=arcblue!60,fill=layerfill]
    (7.06,-.54) rectangle (11.38,.54);
\foreach \x/\name/\lab in {0/a/{p^-},1.5/b/{u^+},3/c/{u^-},4.5/h/{w^+},6/d/{w^-},7.56/e/{x^+},9.17/f/{x^-},10.8/g/r}{
 \node[port] (\name) at (\x,0) {$\lab$};
}
\draw[pointto] (a)--(b);
\draw[pointto] (b)--(c);
\draw[pointto] (c)--(h);
\draw[pointto] (h)--(d);
\draw[linkarc] (d)--node[above] {$e$}(e);
\draw[direct] (e)--node[above] {$f_1$}(f);
\draw[direct] (f)--node[above] {$f_2$}(g);
\node at (2.25,-.92) {Earlier visit};
\node at (9.17,-.92) {Suffix after the last entrance};
\end{tikzpicture}
\caption{A prescribed path at one level may visit $U_C$ several
times. Shading denotes membership in $U_C$. In the matching, the
row for $e$ is assigned to the column for $f_1$, the row for
$f_1$ to the column for $f_2$, and the row for $f_2$ to the
pivot singleton.}
\label{fig:suffix}
\end{figure}

\subsection{Changing the anchor at a child}\label{sec:prefix}

For each node $C$ of the final forest choose any pinned output
$r_C\in P_C\cap T^+$. By construction $r_C\ne p^+$. We use
copy $r_C$ for this node. We did not require a child to use
the same anchor as its parent. The following lemma explains
why we can combine assignments using the two copies.

\begin{lemma}\label{lem:compare}
Let $D$ be a parent at depth $d$ and $C$ one of its children.
Put $r=r_D$ and $s=r_C$. If $r\ne s$, then for every private
position $g$ of the prefix of length $d$, the pair column
$\two{[r,g]}{[s,g]}$ is redundant for
$\mathcal C[A\cup\{z\}]$.
\end{lemma}
\begin{proof}
Both $r$ and $s$ occur in the sets of $Y$ at $D$ and at
each ancestor of $D$ by~\eqref{eq:vertical}. At each of these
nodes apply Lemma~\ref{lem:observe} with anchor $r$ and $w=s$.
In copy $r$ the singleton at every pivot for $s$ through level
$d$ is therefore redundant. Adjoin all these singletons in
copy $r$. By Lemma~\ref{lem:persist}, this does not change
the maximum.

In each of copies $r$ and $s$ take just the arc columns ending
in the prefix and the singletons at the pivots for $s$ in the
prefix. In copy $s$ the latter were present originally. In
copy $r$ we have just adjoined them. These two subfamilies have
identical tagged assignments under the correspondence between
their private rows, with the common output rows fixed. In
particular, no column chosen in either copy sees a private
row outside the prefix. The private squares are positive by
Lemma~\ref{lem:private}. Thus Lemma~\ref{lem:mirror} applies
and makes every asserted pair column redundant for these two
subfamilies together. By Lemma~\ref{lem:persist} the same holds
in the enlarged family, and hence also before adjoining the
redundant singletons. If $\beta=0$, the comparison uses only
the arc columns.
\end{proof}
\FloatBarrier

\section{Bounding the number of marked links}\label{sec:transfer}

Recall that $A$ consists of the heads of the earlier orientations
whose tails are in $M$, and that $z$ is the output of a successful
head test. We show that
\begin{equation}\label{eq:increase}
             \nu(\mathcal C[A\cup\{z\}])=\nu(\mathcal C[A])+1 .
\end{equation}
This will give us the second list in Lemma~\ref{lem:product}.

We first construct a bipartite graph using the actual occurrences
in $Y$. This graph depends on the particular successful call.
We show that all its rows are possible. We then use
Lemmas~\ref{lem:move} and~\ref{lem:compare} to obtain its columns
as redundant columns of the fixed graph. This second step is
needed because the same two graphs in Lemma~\ref{lem:product}
must work for all the marked orientations at the fixed $p,t$.

\subsection{Routing inside the minimizing set}\label{sec:inside}

Reverse all the arcs of $D_{\forest}$, without any source or sink
arcs, and again distinguish the unit copies. We call a reversed
arc with both endpoints in $Y$ an \emph{internal arc}, and one
with tail outside $Y$ and head in $Y$ an \emph{exterior arc}.
Let $C_z$ be the unique root with $z\in Y_{C_z}$.
A \emph{terminal occurrence} in $Y$ is any $(C,x)\in Y$ with
$x\in T$, whether or not $x$ was pinned at $C$.

\begin{lemma}\label{lem:routeinside}
Place one unit at the head of each exterior arc, keeping the
units distinct, and one further unit at $(C_z,z)$. All these
units can be routed to terminal occurrences in $Y$ on
pairwise arc-disjoint internal paths. A unit already at a
terminal occurrence may use a path of length zero.
\end{lemma}
\begin{proof}
For a set $S\subseteq Y$ let $e(S)$ be the number of exterior
arcs ending in $S$. Let $a(S)$ be the number of internal arcs
from $S$ to $Y\setminus S$, in the reversed digraph.
Suppose $S$ is nonempty and contains no terminal occurrence.
Removing $S$ from $Y$ preserves all pins and exclusions. If
this exposes a forward vertical arc, the new cost is at least
$\Gamma$, strictly larger than the optimum. Otherwise the cost
must also increase strictly, since $Y$ is the least minimizer.
In both cases, counting the full finite capacities of the
verticals, we have
\begin{equation}\label{eq:inside}
  0<d_{D_{\forest}}(Y\setminus S)-d_{D_{\forest}}(Y)
             = a(S)-e(S).
\end{equation}
Indeed the newly exposed forward arcs go from $Y\setminus S$
to $S$, and the forward arcs saved go from $S$ to the outside
of $Y$. This explains both terms after reversal.

Take the digraph of internal arcs. Add a new source and one
unit arc from it to the location of each placed unit. Join
each terminal occurrence in $Y$ to a new sink by an arc of
capacity greater than the total number $q$ of units. Consider
a cut whose source side, apart from the source, is $S$.
If $S$ contains a terminal occurrence, the cut costs more
than $q$. Otherwise its cost is
\[
             q-e(S)-\ind[(C_z,z)\in S]+a(S)\ \geq\ q .
\]
This follows from~\eqref{eq:inside} and integrality for
nonempty $S$, and directly for $S=\emptyset$. Thus a flow of
value $q$ exists. Taking an integral flow and deleting cycles
gives the required paths.
\end{proof}

\subsection{A square on all the local rows}\label{sec:localrows}

We now define the bipartite graph for this particular $Y$,
called the \emph{local graph}. For each internal or exterior
arc $f$ take a row $R_f$. Thus we take one row for every arc
ending in $Y$, whether or not its tail belongs to $Y$. Take
one more row $R_z$ at $(C_z,z)$ for the extra unit. At an
occurrence in $Y$ the incoming positions consist of the rows
of arcs ending there and, if applicable, this additional row.

Each arc $f$ of the reversed forest determines an arc
$\iota(f)$ of the chain digraph $D_{\rm ch}$. Use the same
arc and unit within the copy of $\rev B$, or the same reversed
delayed or vertical arc between the corresponding levels.
In particular, the identity $\iota(f)$ specifies the depth
of the node containing the head of $f$. Set
$\iota(R_f)=\iota(f)$ and $\iota(R_z)=\xi_z$ for use in the tags.

The columns of the local graph are as follows.
\begin{enumerate}
\item For each internal arc $f$ take a column with a neutral
edge to $R_f$. For each incoming row $R$ at the tail occurrence
of $f$, include an edge to $R$ tagged
$(\iota(R),\iota(f))$.
\item For each terminal occurrence in $Y$, take a singleton
at every incoming row there, including $R_z$ if $z$ is a
terminal output.
\end{enumerate}

We need to distinguish internal and exterior occurrences of
the same arc identity. A terminal input, or even a nonterminal
input, may belong to the sets of several nodes at the same
depth. Consequently its incoming gate in the reversed digraph
can give several rows. The following observation is the reason
we can still use the same tags as in the fixed graph.

\begin{lemma}\label{lem:unique}
For each arc of $D_{\rm ch}$ there is at most one internal
arc with this identity in the reversed forest. At each fixed
occurrence, the incoming rows have distinct identities.
Consequently every transition tag occurs on at most one edge
of the local graph.
\end{lemma}
\begin{proof}
Fix a level and an arc identity ending at that level. If the
head is an output, then by Lemma~\ref{lem:merge} it belongs
to the set $Y_C$ of at most one node $C$ at this depth.
Within this node the arc is determined, since a nonroot node
has only one parent. This covers in particular every reversed
delayed arc and every reversed vertical arc.

Suppose that the head is an input $v^-$. The only reversed
arc entering this input is the reversed gate $v^+v^-$.
For it to be internal, the output $v^+$ must belong to the
same $Y_C$. Again there is at most one such node, even if
$v^-$ occurs at several nodes.

At any fixed occurrence, arcs ending there come from its
own node or its unique parent. Different incident arcs have
different identities, including their unit numbers. The
additional row $R_z$ has its own identity. A transition tag
specifies the internal arc column by its second entry, and
the incoming row at that particular tail by its first entry.
This proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:localpositive}
All rows of the local graph are jointly possible.
\end{lemma}
\begin{proof}
Use the paths of Lemma~\ref{lem:routeinside}. Start each path
with the row of the corresponding exterior arc, or with $R_z$
for the extra unit. Assign this row to the first internal
arc column of the path. Assign the row of each internal arc
of the path to the next arc column. At the end assign the last
row to its singleton at the terminal occurrence. A path of
length zero assigns its starting row directly to its singleton.

The starting rows are distinct, even if several units are at
the same occurrence. The paths use distinct internal arcs.
Thus all last rows are distinct, and the required singleton
columns are available. Take the internal arc columns and only
the singleton columns just used. Assign each unused internal
arc column its own row. We have now covered every row exactly
once. Indeed, all exterior rows and $R_z$ start paths, and
each internal arc row is used either on a path or by its own
column.

The multiset of this matching specifies all the transitions by
Lemma~\ref{lem:unique}. The selected singletons are forced and
every remaining arc column uses its own row. Thus this multiset
occurs exactly once in the chosen square. This proves the lemma.
\end{proof}

\subsection{Obtaining the local columns in the fixed graph}\label{sec:transport}

For ease of notation write $\mathcal C^+=\mathcal C[A\cup\{z\}]$.
Recall the anchor $r_C$ chosen for each node in
Section~\ref{sec:prefix}. We define a map $\phi$ from the local
rows to the rows of $\mathcal C^+$ by
\begin{equation}\label{eq:phi}
 \phi(R_f)=[r_C,\iota(f)]\quad\text{if the head of $f$ is at $C$},
        \qquad \phi(R_z)=\xi_z .
\end{equation}
We claim that this map is injective. Within one node the arc
identity determines the incoming arc and its head occurrence.
Arcs ending at different depths have different identities.
Two distinct nodes at the same depth use different anchors by
Lemma~\ref{lem:merge}, since their anchors belong to their
respective sets of outputs. Finally, the common row $\xi_z$
is distinct from all private rows. This proves injectivity.
In particular, a reversed gate internal at one node and exterior
at another gives two different image rows.

For a column of the local graph, by its \emph{image column}
we mean a new column whose edges go to the images under $\phi$
of exactly its incident rows, with the same tags and multiplicities.
We now show that all these columns can be added without increasing
$\nu(\mathcal C^+)$.

\begin{lemma}\label{lem:transport}
Every image column is redundant for $\mathcal C^+$.
\end{lemma}
\begin{proof}
First consider a singleton at an incoming row of a terminal
occurrence $(C,w)$. The port $w$ belongs to $T\cap Y_C$.
In copy $r_C$, the image of the row is one of the incoming
positions at $w$ in level $\lev(C)$. This also holds for
the additional row if the terminal occurrence is $(C_z,z)$.
Lemma~\ref{lem:observe} with $r=r_C$ gives the asserted
redundancy.

Next consider the column of an internal arc $f$ ending at a
node $C$. Its tail occurrence is at a node $D$, where $D=C$
or $D=\parn(C)$. Begin with a fresh copy of
$c_{r_C,\iota(f)}$ from $\mathcal C^+$. Its self assignment
is already to $\phi(R_f)$ with the neutral tag.

Let the tail occurrence of $f$ be $(D,x)$. Every chain arc
ending at $x$ at level $\lev(D)$ has a corresponding arc $g$
ending at $(D,x)$ in the reversed forest. Indeed, within the
level the arcs are just those of $\rev B$, and the arcs from
the preceding level come from the unique parent of $D$ when
that level exists. All these arcs yield local rows, including
the exterior ones. Conversely every such local arc row arises
in this way. The numbered starts at $p^-$ cannot occur at
this tail, since $(D,x)\in Y$ and $p^-\notin Y_D$. The only
common row that can occur is $\xi_z$, since a tail in the first
level belongs to a root avoiding $A$. When it occurs, $D=C_z$
and $x=z$, so this assignment is already correct.

It remains to check the assignment for each arriving arc $g$.
In the column we started with, this edge has tag
$(\iota(g),\iota(f))$ and is incident with the row
$[r_C,\iota(g)]$. We need the same tag at the row
$\phi(R_g)=[r_D,\iota(g)]$. If $D=C$ or $r_C=r_D$, the rows
are the same. Otherwise $D$ is the parent of $C$, and
$\iota(g)$ is a private position of the prefix ending at
depth $\lev(D)$. By Lemma~\ref{lem:compare}, the pair column
for these two rows is redundant for $\mathcal C^+$. We may
therefore move the edge to the required row by
Lemma~\ref{lem:move}, retaining its tag. We do this for each
such edge, as illustrated in Figure~\ref{fig:transport}.

The resulting column is redundant for $\mathcal C^+$ by
successive applications of Lemma~\ref{lem:move}. The description
of all the incoming positions shows that it has exactly the
edges of the image column. In particular it has no other
neighbors outside the image of $\phi$. This proves the lemma.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\draw[draw=arcblue!55,fill=layerfill,rounded corners=6pt]
 (-.85,.43) rectangle (4.68,1.75);
\draw[draw=arcblue!55,fill=layerfill,rounded corners=6pt]
 (-.85,-1.78) rectangle (4.68,-.42);
\node[anchor=east] at (-1,1.1) {Parent copy $r_D$};
\node[anchor=east] at (-1,-1.1) {Child copy $r_C$};
\node[draw=navyink,fill=white,rounded corners=3pt,inner sep=4pt] (A) at (.26,1.1)
   {$[r_D,\iota(g)]$};
\node[draw=navyink,fill=white,rounded corners=3pt,inner sep=4pt] (B) at (.26,-1.1)
   {$[r_C,\iota(g)]$};
\node[draw=navyink,fill=white,rounded corners=3pt,inner sep=4pt] (E) at (3.55,-1.1)
   {$[r_C,\iota(f)]$};
\node[draw=navyink,fill=white,inner sep=4pt] (F) at (6.85,0) {Column of $f$};
\draw[ordinary] (E)--(F.south);
\draw[special] (B.north east)--(F.west);
\draw[ordinary] (A.east)--(F.north west);
\draw[gray,thick,densely dotted] (A.south)--(B.north);
\node[font=\footnotesize,fill=white,inner sep=1.6pt] at (3.52,.79) {New endpoint};
\node[font=\footnotesize,fill=white,inner sep=1.6pt] at (3.15,-.5) {Old endpoint};
\end{tikzpicture}
\caption{The internal arc $f$ goes from a parent to a child in
the reversed forest. The arc $g$ arrives at its tail in the
parent. The dashed assignment is replaced by the upper solid
assignment with the same tag. The dotted line indicates the
two rows of a redundant pair column. The self assignment of
$f$ stays in the child copy.}
\label{fig:transport}
\end{figure}

\begin{lemma}\label{lem:increase}
For a successful head test we have
$\nu(\mathcal C[A\cup\{z\}])=\nu(\mathcal C[A])+1$.
\end{lemma}
\begin{proof}
Let $\mathcal E$ consist of the image columns of the local
graph. By Lemma~\ref{lem:localpositive} and injectivity of
the map $\phi$ in~\eqref{eq:phi}, there is a positive square on the whole image of
$\phi$ using columns of $\mathcal E$. Moreover, these columns
have no neighbor outside this image. Thus $\nu(\mathcal E)$
equals the number of image rows. Since $\xi_z$ is one of
these rows, the singleton $\sng{\xi_z}$ cannot increase this
maximum.

By Lemma~\ref{lem:persist}, $\sng{\xi_z}$ is redundant for
$\mathcal C^+\cup\mathcal E$. By Lemma~\ref{lem:transport}
each member of $\mathcal E$ was redundant for $\mathcal C^+$.
Applying the last assertion of Lemma~\ref{lem:persist} shows
that $\sng{\xi_z}$ is redundant for $\mathcal C^+$ itself.

Suppose $\nu(\mathcal C^+)=\nu(\mathcal C[A])$. Take a maximum
positive square in $\mathcal C[A]$. This square avoids the
row $\xi_z$ and is still a positive square in $\mathcal C^+$.
Adding $\xi_z$ and the new singleton $\sng{\xi_z}$ enlarges
it to a positive square. Indeed the singleton must use $\xi_z$,
so every matching in the larger square restricts to exactly
one matching in the old square and conversely. This contradicts
the redundancy just proved. Thus the maximum increases when we
add the row $\xi_z$. By Observation~\ref{obs:subsets} it can
increase by at most one, giving~\eqref{eq:increase}.
\end{proof}

\subsection{Transposing the graph and combining the two tests}\label{sec:combine}

Take the full graph of Section~\ref{sec:columns}, with every
output row available. Interchange rows and columns, keeping all
tags. Make the original private rows the fixed columns. For
$x\in\allout$, let the original row $\xi_x$ give the additional
type $y(x)$. An additional position of this type is always a
copy, with exactly the same tags, including those at the test
columns of the original graph. The width is $b_2$ as given
in~\eqref{eq:b2}. Introduce the $b_2$ distinct dummy types.
The dummy list is positive with the fixed columns by
Lemma~\ref{lem:private}, Observation~\ref{obs:product} and the
dummy construction. This completes the second graph.

\begin{lemma}\label{lem:right}
For every successful call $\headtest(p,A,z)$ there is a list
$D_2$ of $b_2-1$ additional positions such that $D_2+y(z)$ is
positive and $D_2+y(x)$ is not positive for every $x\in A$.
\end{lemma}
\begin{proof}
Work first before transposition. The set of all private rows
is possible in $\mathcal C[A]$. Extend it to a maximum possible
set of rows by Lemma~\ref{lem:extend}. Let $I_0\subseteq A$
index the common rows in this set. By Lemma~\ref{lem:increase},
the maximum increases by one on allowing $\xi_z$. Apply
Lemma~\ref{lem:extend} again. The chosen set must extend by
$\xi_z$ since no old row can extend it. It follows in particular
that $|I_0|\leq b_2-1$.

After transposition take the positions $y(x)$ for $x\in I_0$,
and append distinct dummies to obtain $D_2$ of length $b_2-1$.
With $y(z)$, the fixed columns and the nondummy positions are
jointly possible by the extension just proved. Hence
$D_2+y(z)$ is positive. For $x\in A\setminus I_0$, a positive
full list with $y(x)$ would, on removing the dummy positions,
contradict maximality in $\mathcal C[A]$. For $x\in I_0$ the
two positions of type $y(x)$ preclude positivity. This proves
both assertions.
\end{proof}

\begin{lemma}\label{lem:bound}
At any active node, the number of distinct marked orientations
is at most $\tau^2 b_1 b_2=O(k^{12})$.
\end{lemma}
\begin{proof}
Fix $p,t$ as before. Take all the distinct orientations marked
for this pair, in the order $\prec$. For each of them choose
one successful call. Write $(u_i,v_i)$ for the $i$th orientation
and $M_i,A_i$ for the two sets of its chosen call. Its pair
of column types is $(x(u_i^+),y(v_i^+))$.

By Lemmas~\ref{lem:left} and~\ref{lem:right} we have two lists
of lengths $b_1-1$ and $b_2-1$ which are completed positively
by the two types of this orientation. Consider $i'<i$. If
$u_{i'}^+\notin M_i$, the first list cannot be completed
positively by $x(u_{i'}^+)$. Otherwise, by~\eqref{eq:earlier}
we have $v_{i'}^+\in A_i$ and the second list cannot be
completed positively by $y(v_{i'}^+)$. The two bipartite
graphs are fixed for $p,t$, even though $P,Z,M_i,A_i$ and
the final forest can vary from one call to another. Thus
Lemma~\ref{lem:product} bounds the number of these orientations
by $b_1b_2$.

There are at most $\tau^2$ choices of $p,t$. Since $m\leq k$
and $\tau\leq 4(k+1)$, we have
\begin{align*}
 \omega&=2m^2=O(k^2),&
 J&=m\tau(\tau+1)\omega=O(k^5),\\
 b_1&=k\tau=O(k^2),&
 b_2&\leq m\tau^2(J+1)=O(k^8).
\end{align*}
Consequently the number of distinct marked orientations is
at most $\tau^2b_1b_2=O(k^{12})$. A link marked in more than
one way still contributes only once to $\mathcal M$.
\end{proof}
\FloatBarrier

\section{Correctness and running time}\label{sec:finish}

We now complete the proofs of Lemma~\ref{lem:marks} and
Theorem~\ref{thm:main}. Recall that at an active node $B$ is
the current split graph and we can buy at most $m$ links from
$\Lset$.

\begin{proof}[Proof of Lemma~\ref{lem:marks}]
Lemma~\ref{lem:found} shows that whenever a completion of
size at most $m$ exists, the set $\mathcal M$ constructed by
Algorithm~\ref{alg:solve} contains a link of a minimum completion.
Lemma~\ref{lem:bound} gives $|\mathcal M|=O(k^{12})$ at every
active node.

It remains to bound the time to construct $\mathcal M$ at one
node. By Lemma~\ref{lem:cert}, the head test takes polynomial
time and the size of its returned set on failure is at most
\[
         m\tau^2(\omega+1)+J+1=O(k^5).
\]
Thus, by Lemma~\ref{lem:local}, a single local search takes
$2^{O(k\log k)}n^{O(1)}$ time. We start at most
$2|\Lset|\,2^\tau\tau^2$ such searches, accounting for the
orientations, the sets $P$ and the choices of $p,t$.
Since $\tau\leq 4(k+1)$ and $|\Lset|\leq\binom n2$, the total
time including the union of the marks is
$2^{O(k\log k)}n^{O(1)}$.
\end{proof}

\begin{lemma}\label{lem:correct}
For each call to $\solve(B,\Lset,m,T)$ in a compression step,
Algorithm~\ref{alg:solve} returns a completion of size at most
$m$ if one exists, and returns $\fail$ otherwise.
\end{lemma}
\begin{proof}
We use induction on $m$. If $B$ is $\lambda$-feasible the
empty set is a valid answer. If $B$ is not $\lambda$-feasible
and $m=0$, no completion is possible. Further, a failure of
the $\beta$-feasibility test rules out any completion of size
at most $m$, as shown in Section~\ref{sec:node}. Thus we may
assume the node is active. For every child, adding the still
missing reference links to the child's split graph gives a
$\lambda$-feasible graph, so the same terminal set is valid
in that child.

First suppose the algorithm returns a set from a branch buying
$e$. By the induction hypothesis the set $S$ returned by this
child is a subset of $\Lset\setminus\{e\}$ of size at most $m-1$,
and $(B+\{e\})+S$ is $\lambda$-feasible. Thus $S\cup\{e\}$
is a completion of $B$ of size at most $m$.

Conversely, suppose a completion of size at most $m$ exists.
By Lemma~\ref{lem:marks}, there is a minimum completion $S$
and a link $e\in S\cap\mathcal M$. In the child buying $e$,
the set $S\setminus\{e\}$ is an available completion of size
at most $m-1$. By induction that child succeeds. Hence the
algorithm returns a completion, either from this child or
from an earlier successful child.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Run the compression steps of Section~\ref{sec:compression}.
In step $i$, compute the terminal set from the reference set
$S_{i-1}\cup\{e_i\}$ and call $\solve(D(G_i),L_i,k,T)$.
By Lemmas~\ref{lem:correct} and~\ref{lem:split}, the call
finds a valid augmentation of $G_i$ of size at most $k$ if
one exists. The argument of Section~\ref{sec:compression}
shows that failure at any step implies that the original
instance is a \NO-instance. If all steps succeed, the set
returned at the last step is a solution. If $L=\emptyset$,
the initial feasibility check already decides the instance.

For the running time, take $k\geq 2$. The cases $k=0,1$ can
be handled in polynomial time by testing the empty set and,
if allowed, each single link. At every main node, all feasibility
tests take polynomial time. The additional work at an active
node, excluding the recursive calls of Algorithm~\ref{alg:solve},
is bounded by Lemma~\ref{lem:marks}. By the same lemma there
is a constant $c$ such that the number of children is at most
$c k^{12}$. Each child decreases $m$ by one. Hence the main
search tree of a compression step has at most
\[
               \sum_{j=0}^{k}(c k^{12})^j
             \ \leq\ (1+c k^{12})^k
             \ =\ 2^{O(k\log k)}
\]
nodes. In particular, all local calls of Algorithm~\ref{alg:mark}
are included in the work at a single main node. At the main node we create at most one child for each distinct
underlying link in $\mathcal M$.

There are at most $|L|\leq\binom n2$ compression steps. Multiplying
the number of steps, the number of nodes per step and the work
per node gives $2^{O(k\log k)}n^{O(1)}$ time after reading the
input. The preliminary reductions bound $k$ and $\lambda$ by
polynomials in $n$ before we build any of the networks. We can
fix all orders and all choices of representatives in advance,
and use deterministic maximum flow algorithms. The minimum
completions, the states used to analyze the head test and the
perfect matchings used for counting are never enumerated.
This completes the proof.
\end{proof}

\Needspace{12\baselineskip}
\section*{History}
In an earlier approach, we guessed the size $s$ of a minimum
completion and partitioned the links into $s$ classes. We looked
for a completion containing one link from each class. At a
branching step we could either choose a link or restrict the
choices in one or two classes. Accounting for these restrictions
over all pairs of classes led to a running time bound of
$2^{O(k^2\log k)}n^{O(1)}$.

Could we restrict the choices for one link without carrying the
restrictions over to the next link? This led to the two searches
in Section~\ref{sec:algorithm}. An earlier proof of the bound on
the number of marked links used linear algebra. The difficulty
in giving a combinatorial proof was to compare the matchings
for two different choices of the terminal at the end of a path.
Using the same tags in the two copies allows us to make this
comparison by pairing matchings, as in Lemma~\ref{lem:mirror}.

\Needspace{10\baselineskip}
\section*{AI Statement}
We used \mbox{OpenAI Codex Astra 6.3} extensively to develop the
proofs of our main results. It also contributed substantially to
drafting this paper and incorporated our feedback and suggestions
over several rounds of revision. 
A thorough human review of the mathematical arguments and proofs
is currently underway. Our goal is to ensure that we fully understand
each step of the proofs. Once the review is complete, we intend to
further simplify and clarify the presentation.

\phantomsection

\end{document}